\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,xcolor}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{23,52,70}
\definecolor{sea}{RGB}{13,97,108}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Does one more observation help optimally tuned Lasso?},pdfauthor={PaperLab research draft}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\prox}{prox}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator*{\argmin}{arg\,min}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\sffamily\color{sea} RESEARCH DRAFT \quad $\cdot$ \quad 30 DECEMBER 2026\par}
\vspace{2.2em}
{\LARGE\bfseries\color{ink} Does one more observation help\\[.25em]
optimally tuned Lasso?\par}
\vspace{1.2em}
{\normalsize A question proposed by Debsurya De\par}
\end{center}
\vspace{1em}
\begin{abstract}
We study the effect of adding a single observation on the expected
prediction risk of the Lasso, taking at each sample size the infimum
of this risk over deterministic penalties. We consider a fixed
nonzero regression vector in fixed dimension and i.i.d.\ centered
Gaussian covariates with positive definite covariance. The errors are
i.i.d., have mean zero and positive finite variance, and are independent
of the covariates.

We show that the optimal risk is strictly decreasing for all
sufficiently large sample sizes $n$. More precisely, the risk is
asymptotic to $C/n$ and the improvement from one additional
observation to $C/n^2$, where $C$ is the noise variance times the
expected number of variables selected in a limiting Gaussian
experiment at its optimal penalty. Thus a nonzero coefficient, however
small, can make a different contribution to the improvement than a
zero coefficient. We describe what happens between these two cases
by allowing a coefficient to be of order $n^{-1/2}$. In this regime
the two asymptotic constants can differ.

Our proof couples the experiments at consecutive sample sizes by
conditioning on the errors. For Gaussian errors we give a second
proof by conditioning instead on the design, determine the asymptotics
of the optimal penalty, and give an explicit sufficient sample size
depending on the signal only through its variance. In this setting
strict improvement holds at every sample size in dimension one.
In higher dimensions the optimal risk can increase at a finite step
or remain constant for arbitrarily many initial steps.

Finally, we give examples of dependent errors with the same first
two conditional moments for which the optimal risk increases
infinitely often. We also study a rule for choosing the penalty from
the training data in the Gaussian model. It achieves the same
asymptotic improvement at every fixed nonzero signal, though for
this rule the onset of improvement need not be uniform at fixed
signal variance.
\end{abstract}
\vfill
\noindent{\color{sea}\rule{.19\linewidth}{.6pt}}\par
\smallskip
\noindent\begin{minipage}{\linewidth}
\small
\textbf{Provenance.} Debsurya De proposed investigating whether the
eventual monotonicity theorem of Dusini and Patil extends to the Lasso.
ChatGPT prepared the research brief and suggested several approaches.
AI agents developed the proofs and counterexamples, wrote the entire
first draft and carried out the mathematical and editorial revisions.
No human editing of the text or verification of the proofs is documented.
Lean checks supporting results and a conditional oracle comparison.
The probabilistic arguments remain informal. Appendix~\ref{w10notes}
describes the division of work.
\end{minipage}
\clearpage
{\small\tableofcontents}
\clearpage

\section{Introduction}\label{model}

Suppose we are estimating two regression coefficients, and that
we have already chosen the penalty for the Lasso giving the smallest
expected prediction error. We are offered one more independent
observation, with the opportunity to choose the penalty anew.
Should we accept?

Were we free to use any estimator, we could of course do at least as
well as before, simply by ignoring the new observation. But there
is in general no choice of a single penalty that lets us ignore one
row of the design matrix. Dusini and Patil~\cite{DP} recently showed
that, for ridge regression in a Gaussian design, we should indeed
accept once we have sufficiently many observations. They also
computed how much we stand to gain. We ask the same questions for
the Lasso.

To see what we might expect to be different, let us compare the two
regression vectors
\[
                         (b,b)\qquad\text{and}\qquad(b,0),
                  \qquad b\ne0.
\]
Suppose for the moment that the errors are Gaussian and that the
columns of the design are orthogonal and of equal length. The Lasso
then shrinks both least squares estimates towards zero by the same
amount, stopping each at zero. Let us measure the coefficients in
units of the standard error of either least squares estimate, and
shrink by $z$ in these units.

What does this cost us on the first coordinate? As $|b|$ in standard
errors tends to infinity with $z$ fixed, the effect of shrinking is
simply to introduce a bias of magnitude $z$. Thus the increase in
mean squared error tends to $z^2$. For $(b,b)$ we pay this price
twice. For $(b,0)$ the unpenalized estimate on the second coordinate
is a standard normal $g$, and the saving there is
\[
 \E\big[g^2-(|g|-z)_+^2\big]=2z\,\E|g|+O(z^2).
\]
In particular, if we now take $z$ small, the saving is of first order
in $z$, while the cost on the first coordinate is only of second order.

We might therefore expect that in the second problem it is worth
shrinking even the first estimate by an appreciable fraction of a
standard error, however many observations we have. How much does this
reduce the value of an additional observation? And, if we replace
the zero by a very small nonzero coefficient, which of the two
answers should we expect to see?

\subsection{Model and prediction risk}

We consider a random design, so that even in the case of independent
standard Gaussian covariates the orthogonality in the preceding
example will hold only approximately. Fix $d\ge1$, a positive definite
matrix $\Sigma\in\R^{d\times d}$, a nonzero vector $\beta\in\R^d$ and
$\sigma>0$. We observe
\[
              y_i=x_i^\top\beta+\varepsilon_i,\qquad i=1,\ldots,n,
\]
where the $x_i$ are i.i.d.\ $N(0,\Sigma)$ and the $\varepsilon_i$
are independent of the design and i.i.d.\ with mean zero and variance
$\sigma^2$. One may take the errors to be Gaussian throughout on a
first reading. We keep the entire law fixed as we add an observation.

Write $X$ for the matrix with rows $x_i^\top$ and $y$ for the vector
of responses. For $\lambda\ge0$ let
\[
 \widehat b_n(\lambda)\in
 \argmin_{b\in\R^d}\left\{\tfrac12|y-Xb|^2+\lambda\|b\|_1\right\}.
\]
Here $|\cdot|$ denotes Euclidean length, and we write $\|\cdot\|$ for
the operator norm of a matrix. We work in the given coordinates,
without centering, fitting an intercept or standardizing the columns.
Tibshirani's original formulation~\cite[eq.~(1)]{T96} bounds
$\|b\|_1$ instead. The multiplier corresponding to a given bound
can depend on the sample, a distinction that matters when we ask for
one penalty to use on every sample.
If we average the squared loss over the observations, the corresponding
penalty is $\lambda/n$. Among minimizers we take the one of smallest
Euclidean norm, in particular at $\lambda=0$. We will see in
Section~\ref{prelim} that this convention is measurable and in
Proposition~\ref{w09jump} why the choice at zero matters. We include
$\lambda=\infty$ with $\widehat b_n(\infty)=0$.

For an independent test covariate $x_0$ of the same law, define
\begin{align*}
 R_n(\lambda)&=\E[(x_0^\top(\widehat b_n(\lambda)-\beta))^2]
 =\E|\Sigma^{1/2}(\widehat b_n(\lambda)-\beta)|^2,\\
 R_n^*&=\inf_{\lambda\in[0,\infty]} R_n(\lambda).
\end{align*}
The expectation includes the training data. In particular, our oracle
knows the population and chooses one number for each $n$ before seeing
the sample. Some of the risks in the infimum can be infinite for small
$n$, but the choice $\lambda=\infty$ always gives finite risk. It also
explains our exclusion of $\beta=0$, for which $R_n^*=0$ for all $n$.

\subsection{Main results}

In our example with orthogonal columns of length $\sqrt n$, shrinking
by $z$ standard errors amounts to taking $\lambda=z\sigma\sqrt n$.
To see the effect of this choice more generally, let us write
\[
 t=\lambda/\sqrt n,\qquad Q_n(t)=nR_n(t\sqrt n),
 \qquad S=\supp(\beta),\quad s=|S|.
\]
Substituting $b=\beta+u/\sqrt n$ and subtracting the objective at
$\beta$, we obtain
\[
 \frac12 u^\top\frac{X^\top X}{n}u
 -\left\langle\frac{X^\top\varepsilon}{\sqrt n},u\right\rangle
 +t\sum_{j=1}^d\big(|\sqrt n\,\beta_j+u_j|-|\sqrt n\,\beta_j|\big).
\]
The Gram matrix converges almost surely to $\Sigma$ and the score
$X^\top\varepsilon/\sqrt n$ converges in distribution to
$Z\sim N(0,\sigma^2\Sigma)$. On any fixed ball in $u$, the summands
for $j\in S$ eventually equal $\sign(\beta_j)u_j$, whereas for
$j\notin S$ they remain $|u_j|$. This suggests considering
\begin{align*}
 U_t&=\argmin_{u\in\R^d}\Big\{\tfrac12 u^\top\Sigma u-Z^\top u
 +t\big[\sign(\beta_S)^\top u_S+\|u_{S^c}\|_1\big]\Big\},\\
 F(t)&=\E[U_t^\top\Sigma U_t],\qquad C=\min_{t\ge0}F(t).
\end{align*}
Write $t_*$ for the unique minimizer of $F$, whose existence and
uniqueness we prove in Proposition~\ref{w04:cost}.

\begin{theorem}[Improvement from one additional observation]\label{main}
In the model above, for any fixed $\beta\ne0$,
\[
 nR_n^*\longrightarrow C,\qquad
 n^2(R_n^*-R_{n+1}^*)\longrightarrow C>0.
\]
In particular, the optimal risk decreases strictly at every sufficiently
large sample size. The infimum is attained for all sufficiently large
$n$, and a sequence of deterministic penalties satisfies
\[
 R_n(\lambda_n)-R_n^*=o(n^{-1})
 \quad\Longleftrightarrow\quad
 \lambda_n/\sqrt n\longrightarrow t_*.
\]
Moreover, for fixed $d,\Sigma$ and error law there exist $c>0$ and
$n_0<\infty$ such that, for all $n\ge n_0$ and all $\beta$ satisfying
$n\beta^\top\Sigma\beta\ge9d\sigma^2$, we have
$R_n^*-R_{n+1}^*\ge c/n^2$.
\end{theorem}

For instance, with $\Sigma=I_2$ the values of $C/\sigma^2$ for
$(b,b)$ and $(b,0)$ are $2$ and approximately $1.663$, respectively.
The second number, already computed by Fischer and
Heuer~\cite[Appendix~L]{FH}, has a simple interpretation. Count the
first variable as selected, and count the second if $(U_{t_*})_2\ne0$.
The probability of this latter event is approximately $0.663$.
More generally, we count all of $S$ and those indices outside $S$ on
which $U_t$ is nonzero. As we will see in Section~\ref{w04:geometry},
even for correlated covariates the expected count at $t_*$ is exactly
$C/\sigma^2$, though at other $t$ it can differ from $F(t)/\sigma^2$.

Now replace $(b,b)$ by $(b,b')$. For any fixed $b'\ne0$, we still get
$2$, however small $b'$ is. On the other hand, the last assertion of
Theorem~\ref{main} gives strict improvement for all sufficiently
large $n$ \emph{simultaneously} for all $b'$, even $b'=0$. How do
we reconcile the uniformity of this conclusion with the discontinuity
of the asymptotic constant? We will prove a more general comparison
in Proposition~\ref{w05prop} which allows us, for instance, to take
$b'$ equal to one standard error at the smaller sample size. We keep
this coefficient fixed within each pair of sample sizes, changing it
only between pairs. The two scaled quantities in Theorem~\ref{main}
then have different limits. After dividing both limits by $\sigma^2$,
we find that the expected number of variables selected in the limiting
experiment lies strictly between them (Corollary~\ref{w03:crossover}).

\subsection{Relation to previous work and outline of the proofs}

One might be tempted to deduce the second limit in Theorem~\ref{main}
from the first by differencing $C/n$. Even an estimate as precise
as $R_n^*=C/n+O(n^{-2})$ would not suffice. For instance, a term
$(-1)^n C/n^2$ in the risk would be barely visible in a plot of the
learning curve, yet it would reverse the sign of every other step.
We must therefore understand which part of the risk changes when
we add an observation.

For standard Gaussian covariates and Gaussian noise, Nakkiran et al.~\cite[Theorem~1]{N}
showed that the optimal ridge risk is nonincreasing at every sample
size. One feature of the general covariance result of Dusini and
Patil~\cite[Theorems~3.1--3.2 and Lemmas~B.4--B.5]{DP} is that the leading term
$d\sigma^2/n$ in the risk is the same for every bounded penalty.
Having shown that the optimal penalty stays bounded, they identify
its limit by minimizing the coefficient of $n^{-2}$, a quadratic in
the penalty. In their normalization with summed loss this gives
$\sigma^2\tr(\Sigma^{-1})/(\beta^\top\Sigma^{-1}\beta)$, while the
leading gain is always $d\sigma^2/n^2$.

For the Lasso with Gaussian errors, whether we can restrict ourselves
to bounded penalties at all depends on whether even one coordinate of
$\beta$ is zero. If so, the optimal penalty is asymptotic to a positive
multiple of $\sqrt n$, and the choice of this multiple already affects
the coefficient of $n^{-1}$ in the risk. If all coordinates are nonzero,
the optimal penalty is positive for large $n$ but exponentially small.

Patil, Du and Tibshirani~\cite[Section~5 and Figure~G14]{PDT}
explicitly asked whether the monotonicity they obtain for ridge as
a function of the aspect ratio extends to the Lasso. Here we keep
the dimension fixed and ask about adjacent integers. In a related
experiment on the tuned Lasso, Patil et al.~\cite[Figure 8]{PKWR}
vary the dimension with $n=100$ fixed.
For comparison, first send the dimension and sample size to infinity
proportionally in an isotropic model. Suppose the coefficient law
has finite second moment and its nonzero part is bounded away from
zero. For sparse signals Weng et al.~\cite[Theorem~3.3]{WMZ}
encounter the same scalar minimum in a subsequent low-noise limit
when the sampling ratio exceeds that minimum in per-coordinate,
unit-noise units. For dense signals, in the rescaled model (7) of
Weng and Maleki~\cite[Theorem~5]{WM}, the optimal risk agrees with
least squares through two terms as the sampling ratio tends to infinity.

At fixed dimension, the law of $U_t$ already appears as a distributional
limit for fixed designs in Knight and Fu~\cite[Theorem 2]{KF} and for
random designs in Hejn\'y et al.~\cite[Theorems~2.1, 3.3 and
Corollary~3.4]{HW}, who also study the limiting selection pattern.
(Knight and Fu omit the factor $1/2$ in the residual sum of squares,
so their penalty is $2\lambda$.) Even given weak convergence of the
path on compact intervals of scaled penalties, as in Germain and
Roueff~\cite[Theorem~2]{GR}, passing to expectations and minimizing
would give us only the first of the two limits in Theorem~\ref{main}.

For this purpose we exploit the freedom to couple the two experiments
in any way we like, since we are comparing expectations. Conditioning
on the errors, we can rotate the Gaussian design so that the scores
$X^\top\varepsilon/\sqrt n$ at the two sample sizes differ by
$O_{\Pp}(n^{-1})$. For any bounded deterministic sequence of common scaled
penalties, along suitable subsequences the two fits almost
surely eventually have the same support, on which we can compute the
change explicitly. To pass to expectations we need a separate bound
valid even when the supports disagree. With Gaussian errors we can
also condition on the design and integrate over all possible supports.
This gives a second proof of the fixed-model gain and the rate of
convergence of the optimal scaled penalty in Section~\ref{w06faces}.
Comparing the designs before and after deleting a row gives the
explicit bound in Section~\ref{w11sec}.

Two restrictions in our question will turn out to matter even when
the covariates are independent standard Gaussians. If we allow the
errors to be dependent, the conclusion can fail infinitely often
(Section~\ref{w08:noise}). If instead we allow the penalty to depend
on the observations, we can sometimes improve on the oracle at
precisely the scale of the gain from one observation
(Section~\ref{plugin}). In Section~\ref{bench} we return to the
deterministic oracle and investigate numerically how soon the
asymptotic formulas give good approximations.

\section{The limiting prediction risk}
\subsection{The Lasso with orthogonal columns}
\label{w03orthogonal}

Let us return to $(b,b)$ and $(b,0)$, with $b\ne0$. Suppose for now
that $X$ is deterministic with $X^\top X=nI$, the errors are Gaussian
and the test covariance is $I$. Until we retune the penalty, changing
the second coefficient has no effect on the estimate of the first.
Indeed, completing the square, we see that the Lasso soft-thresholds
each least squares estimate at $\lambda/n$ (cf.~\cite[eq.~(3)]{T96}).

Measuring both the coefficient and the threshold in units of the
standard error $\sigma/\sqrt n$, write
\[
 \eta_z(y)=\sign(y)(|y|-z)_+,\qquad
 \rho(a,z)=\E[(\eta_z(a+Z)-a)^2],\qquad Z\sim N(0,1).
\]
Thus the risk $R_n^\perp$ in this experiment satisfies, by symmetry,
\[
 \frac{n}{\sigma^2}R_n^\perp(z\sigma\sqrt n)
   =\sum_{j=1}^d\rho(a_j,z),\qquad
 a_j=\frac{\sqrt n\,|\beta_j|}{\sigma},\qquad
 z=\frac{\lambda}{\sigma\sqrt n}=\frac t\sigma .
\]
In particular we are comparing $2\rho(a,z)$ with
$\rho(a,z)+\rho(0,z)$ for $a=\sqrt n\,|b|/\sigma$.

For $\beta\ne0$ the optimal risk decreases strictly at every integer
$n\ge d$ and the optimal threshold is unique and finite. Both
conclusions follow from the scalar results of Mousavi, Maleki and
Baraniuk~\cite[Definition~3.2 and Lemmas~4.5, 4.13]{MMB}. Indeed, $R_n^\perp/d$
is their risk for a uniformly sampled entry of $\beta$ in Gaussian
noise of standard deviation $\sigma/\sqrt n$, at threshold $\lambda/n$.
Let us see which part of this risk accounts for the improvement.

Write $\phi,\overline\Phi$ for the standard normal density and upper
tail and $p(a,z)=\overline\Phi(z-a)+\overline\Phi(z+a)$ for the
probability of selection. If we omit the coordinate we incur squared error
$a^2$. Reflecting the negative tail in the scalar law
of P\"otscher and Leeb~\cite[eq.~(5)]{PL} gives
\begin{equation}\label{w03risk}
 \rho(a,z)=a^2(1-p(a,z))+
 \sum_{\delta=\pm1}\int_{z+\delta a}^{\infty}(y-z)^2\phi(y)\,dy .
\end{equation}
In particular $\rho(a,0)=1$ and $\rho(a,\infty)=a^2$, also the
limit by dominated convergence. The squared errors agree at the
endpoints of the tails, so the boundary terms cancel upon
differentiation, giving (with right derivatives at zero,
cf.~\cite[eq.~(221)]{FH})
\[
 \tfrac12\partial_a\rho=a(1-p),\qquad
 \tfrac12\partial_z\rho=zp-\phi(z-a)-\phi(z+a).
\]
Thus if we vary $n$ continuously in the risk formula at fixed finite
$z$, the noise variance derivative of \cite[proof of Lemma~4.13, before (39)]{MMB} becomes
\[
 -\frac{n^2}{\sigma^2}\frac{d}{dn}R_n^\perp(z\sigma\sqrt n)
 =\sum_{j=1}^d\big[\rho(a_j,z)-a_j^2(1-p(a_j,z))\big]>0.
\]
Only the error on selected coordinates remains. This cancellation
will recur in Section~\ref{w05sec}.

We will also use a consequence of \cite[proof of Lemma~4.5]{MMB}. Substituting
$v=y-z$ in the differentiated integrals gives
\[
 \frac{\partial_z\rho(a,z)}{2\phi(z)}
 =\sum_{\delta=\pm1}\int_{\delta a}^{\infty}
       (-v)e^{-zv-v^2/2}\,dv .
\]
This is strictly increasing since each integrand increases for
$v\ne0$. If $a>0$, the integral over $[-a,-a/2]$ grows without
bound as $z\to\infty$, while the negative contribution from $v>0$
stays bounded. Thus the derivative of the total risk, negative at zero,
changes sign just once, at the positive optimum. In particular the
limit at infinity is strictly worse. Strict decrease in $n$ also
follows by keeping the smaller sample's optimal $z$ fixed in the
preceding derivative formula.

For fixed $b\ne0$ we have $a\to\infty$, so by Gaussian tails
$\rho(a,z)\to1+z^2$. At a zero coefficient integration by parts gives
\[
 \rho(0,z)=2\big[(1+z^2)\overline\Phi(z)-z\phi(z)\big].
\]
Thus for $(b,b)$ shrinking by $z$ standard errors costs us $z^2$
twice in the limit. For $(b,0)$ we pay this price only once, while
the saving on the second coordinate has derivative $4\phi(0)$ at
zero (Figure~\ref{fig:shrinkage}).

More generally, for $s>0$ nonzero coefficients we recover $F$ at
$\Sigma=I$,
\[
 F(\sigma z)=\sigma^2\big[s(1+z^2)+(d-s)\rho(0,z)\big].
\]
Since every fixed nonzero coefficient becomes arbitrarily large in
noise units, $F(\sigma z)/(d\sigma^2)$ is exactly the worst-case
soft-threshold risk at sparsity fraction $s/d$ of Donoho, Maleki
and Montanari~\cite[eq.~(2.5)]{DMM}. Differentiating and substituting
the stationary equation back into the risk gives, for $z_*=t_*/\sigma$,
\begin{align*}
 z_*[s+2(d-s)\overline\Phi(z_*)]&=2(d-s)\phi(z_*),\\
 C/\sigma^2&=s+2(d-s)\overline\Phi(z_*).
\end{align*}
For $s<d$, convergence of the optimal threshold in noise units
to $z_*$ is precisely \cite[Lemma~3]{WMZ} with sparsity fraction
$s/d$, nonzero law uniform on the list of nonzero entries of $\beta$,
and noise level $\sigma/\sqrt n$. For $s=d$, take any
$0<\mu<\min_j|\beta_j|$. Weng and Maleki~\cite[Lemma~10]{WM},
applied to the same empirical law, even give the bound
$O(\phi(\mu\sqrt n/\sigma))$ on the optimal threshold in these units.

For $(b,b)$ we obtain $z_*=0$ and $C/\sigma^2=2$. For $(b,0)$ we
recover the calculation of Fischer and Heuer~\cite[eqs.~(96), (212)--(214)]{FH},
with $z_*\approx0.436327$ and $C/\sigma^2\approx1.662600$.
Thus it is worth shrinking even the first estimate by about $0.436$
standard errors. The resulting saving $2-C/\sigma^2$ is exactly the
probability of setting the second estimate to zero at this threshold.

For Gaussian rows, even when $\Sigma=I$, the random Gram matrix
couples the coordinates. Differentiating the scalar risk alone would
miss the change in the law of this matrix with $n$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.98\linewidth]{figures/shrinkage.pdf}
\caption{Soft thresholding in the two examples of
Section~\ref{w03orthogonal}. On the left we show $\eta_z$ at the
limiting optimum for $(b,0)$, with both axes in units of
$\sigma/\sqrt n$. On the right we plot $F(\sigma z)/\sigma^2$ and
mark the two minima. In both examples the first coordinate incurs
a squared bias of $z^2$ in the limit. Only for $(b,0)$ do we gain
to first order in $z$ on the second coordinate.}
\label{fig:shrinkage}
\end{figure}

\subsection{The limiting risk and the number of selected variables}
\label{w04:geometry}

For $(b,0)$ the first coordinate cost us $1+z_*^2$ in units of
$\sigma^2$, yet in the final answer we counted just one for this
coordinate and the probability of selection for the other. Why does
this cancellation occur when we optimize the threshold? We will see
that it persists for arbitrary $\Sigma\succ0$, even though we can
no longer add up the risks of the individual coordinates.

Let $A=\Sigma^{1/2}$ be the positive definite square root, take
$Z=Aq$ with $q=\sigma g$, $g\sim N(0,I_d)$, and put
\[
 D_t=S\cup\{j\notin S:(U_t)_j\ne0\}.
\]
We count all of $S$ since there $U_t$ describes a perturbation of a
nonzero coefficient. Writing $a=\sign(\beta_S)$ and
$f(v)=\|A^{-1}v\|_1$, let
\[
 K=\partial f(A\beta)
 =A^{-1}\{z\in\R^d:z_S=a,\ |z_j|\le1\text{ for }j\notin S\}.
\]
Indeed, a subgradient of absolute value is the sign away from zero
and may be any number in $[-1,1]$ at zero.

\begin{proposition}\label{w04:cost}
Suppose $\beta\ne0$. Then $F$ has a unique minimizer $t_*$ and
\[
 F(t)=\E\,\dist^2(q,tK),\qquad
 F(t)-F(t_*)\ge \frac{\|\beta\|_1^2}{|A\beta|^2}(t-t_*)^2
 \quad(t\ge0).
\]
At the minimizer we have
\begin{equation}\label{w04:identity}
 C=\sigma^2\E|D_{t_*}|.
\end{equation}
If $s=d$, then $t_*=0$ and $C=d\sigma^2$. If $0<s<d$, then
$t_*>0$ and $s\sigma^2<C<d\sigma^2$.
\end{proposition}

The distance and count formulas are consequences of results on
proximal denoising and degrees of freedom. We spell out how these
fit together since it is the optimization in $t$ that turns the
distance into a count.

\begin{proof}
In coordinates $w=Au$ the local objective, up to a constant, is
\[
 \tfrac12|q-w|^2+\max_{k\in tK}\langle k,w\rangle.
\]
This is the first-order denoising problem of Oymak and
Hassibi~\cite[Proposition~4.2 and Corollary~4.1]{OH} for the norm
$f$ at $A\beta$, with no constraints, perturbation $q$ and multiplier $t$.
Thus if $p$ is the nearest point of $tK$ to $q$, we have
$AU_t=q-p=:r$. This gives the distance formula, also immediate
at $t=0$. Since $K$ is compact, convex and excludes zero, we can
apply the Gaussian distance results of Amelunxen et al.\
\cite[Proposition~4.1 and Lemmas C.1--C.2]{ALMT} to
$F(t)/\sigma^2=\E\,\dist^2(g,(t/\sigma)K)$. In particular the
minimum is attained and unique.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/projection.pdf}
\caption{The projection in Proposition~\ref{w04:cost} for $\Sigma=I_2$
and $b>0$. The arrows give the residuals $q-\Pi_{tK}q$ for two
possible scores $q$. For $(b,b)$ we project onto a point, and a small
change of either score in any direction changes the residual by the
same amount. For $(b,0)$ we project onto a vertical segment. Inside
the shaded strip the second coordinate is omitted, and a small
vertical displacement of the score leaves the residual unchanged.
Outside the strip both directions again contribute.}
\label{fig:geometry}
\end{figure}

For $e=A\beta/|A\beta|$, every $k\in K$ has the same component
$\langle e,k\rangle=\|\beta\|_1/|A\beta|=:m>0$ along $e$.
This direction contributes
$\sigma^2+m^2t^2$ to $F(t)$. The remaining expected squared distance
in $e^\perp$ is convex in $t$, since interpolating nearest points
in two dilates of $K-me$ gives a feasible point in the intermediate
dilate and squared length is convex. Thus $F(t)-m^2t^2$ is convex.
At the minimizer $t_*$, for $0<\theta<1$ we have
\[
 F(t_*)\le F((1-\theta)t_*+\theta t)
 \le (1-\theta)F(t_*)+\theta F(t)-m^2\theta(1-\theta)(t-t_*)^2.
\]
Dividing the resulting inequality by $\theta>0$ and letting
$\theta\downarrow0$ gives the claimed bound.

If $s=d$ then $K=\{A^{-1}a\}$ and $F(t)=d\sigma^2+t^2|A^{-1}a|^2$,
giving all the claims. Otherwise, expanding $|q-tk|^2$ uniformly
in $k\in K$ to first order gives
\[
 F'(0+)=-2\E\max_{k\in K}\langle q,k\rangle
 =-2\sigma\sqrt{2/\pi}\sum_{j\notin S}\sqrt{(\Sigma^{-1})_{jj}}<0.
\]
Indeed the prescribed signs contribute zero in expectation and
the free ones give $|(A^{-1}q)_j|$. Thus $t_*>0$ and $C<d\sigma^2$.

To count selected variables we would like to replace one factor of
$r$ in $\E|r|^2$ by $q$. For $t>0$ the distance derivative formula
\cite[eq.~(C.3) and Lemma~C.2]{ALMT} gives exactly the cost of doing so,
\[
 \E\langle p,r\rangle=-\tfrac12t F'(t).
\]
This is also the correlation identity of Oymak, Thrampoulidis and
Hassibi~\cite[Lemma~2.5]{OTH}.

Now extend $a$ by zeros to $\tilde a$ and fit the response
$y'=q-tA^{-1}\tilde a$ with design $A$ and penalty $t\|u_{S^c}\|_1$.
Completing the square shows that the fitted value is $r$. Since
$y'-\E y'=q$, the degrees of freedom of this fit are
$\E\langle q,r\rangle/\sigma^2$. The generalized Lasso formula
of Tibshirani and Taylor~\cite[Theorem~3]{TT} applies with penalty
matrix the coordinate restriction to $S^c$ and Gaussian response of
covariance $\sigma^2 I$. It asks for the expected dimension of
the image under $A$ of the null space of the inactive penalty rows.
Those rows set the coordinates outside $D_t$ to zero. Thus the
image is the span of the columns of $A$ indexed by $D_t$.
Its dimension, or equivalently the trace of the orthogonal projector
onto it, is $|D_t|$ since $A$ is invertible. We conclude that
\begin{equation}\label{w04:stein}
 F(t)-\tfrac12t F'(t)=\E\langle q,r\rangle
 =\sigma^2\E|D_t|.
\end{equation}
This is the familiar active count of Zou, Hastie and
Tibshirani~\cite[Theorem~1]{Zou} with the unpenalized coordinates
included in the count.
At $t_*$ the derivative $F'(t_*)$ vanishes, proving
\eqref{w04:identity}. For any $j\notin S$, $(A^{-1}q)_j$ is unbounded
while $(A^{-1}p)_j$ is bounded at $t_*$. Thus $(A^{-1}r)_j\ne0$ with
positive probability, giving the strict lower bound.
\end{proof}

In particular, $d\sigma^2-C$ is $\sigma^2$ times the expected number
of correctly omitted coordinates in the limiting problem. Here it
is important that we minimize the \emph{expected} squared distance.
For example, if $\beta$ has full support and we were allowed to
choose $t$ after seeing $q$, we would instead compute the squared
distance to a ray. Its expectation is $(d-1/2)\sigma^2$, since along
the axis of the ray we retain only the negative half of a centered
normal coordinate.

\paragraph{Dependence on the signs.}
For $\Sigma=I$ we saw that the support size alone determines $C$.
For general $\Sigma$, even fixing the support itself need not suffice.
In the example concerning the relaxed Gaussian width of Celentano, Montanari and
Wei~\cite[eq.~(13) and Supplement~C.4]{CMW}, like signs on positively correlated
pairs are advantageous. Here like signs can cost us more, even
when the two signal coordinates are uncorrelated.
To see this, take $S=\{1,2\}$ in dimension three and let
\[
 \Sigma=\begin{pmatrix}1&0&c\\0&1&c\\c&c&1+2c^2\end{pmatrix},
 \qquad c\ne0.
\]
The Schur complement of the upper block is $1$. Writing $A_j$ for
the columns of $A$, we have
\[
 A^{-1}(a_1,a_2,z)^\top
 =a_1A_1+a_2A_2+\big(z-c(a_1+a_2)\big)A^{-1}e_3.
\]
The three directions on the right are orthonormal, since
$(\Sigma^{-1})_{33}=1$. Thus changing the signs translates the
interval onto which we project in the third direction. For
$H\sim N(0,\sigma^2)$ we obtain
\[
 F(t)=2\sigma^2+2t^2+
 \E\big(|H+tc(a_1+a_2)|-t\big)_+^2.
\]
For fixed $t>0$ the last expectation is even and strictly convex in
the shift. Its second derivative at $x$ is $2\Pp(|H+x|>t)$, by
differentiating the continuous piecewise linear first derivative
under the expectation. Thus like signs cost more than opposite signs
at every positive $t$, and evaluating at the positive minimizer for
like signs proves the same strict inequality after retuning. Here
the cost on the two signal coordinates was the same for either
choice of signs. We will see in Section~\ref{arstudy} how changing
this cost can reverse the comparison.

\section{The gain from one additional observation}
\subsection{Comparing the two optima}\label{prelim}

We now return to the random design. One might expect that, in order
to compare the minima of the risk curves at sizes $n$ and $n+1$, we
will need a rather precise estimate of how much the optimal penalty
changes. In fact, for our first proof of Theorem~\ref{main} it will
suffice to bound the scaled penalties by a constant.

Indeed, for $n$ large enough that both risks are finite, write $\Delta_n(t)$ for the difference of risks at a common
\emph{scaled} penalty,
\[
 \Delta_n(t)=R_n(t\sqrt n)-R_{n+1}(t\sqrt{n+1}).
\]
Suppose for the moment that the optima are attained at scaled
penalties $t_n,t_{n+1}$. Using each as a competitor at the other
sample size gives
\begin{equation}\label{sand}
 \Delta_n(t_n)\le R_n^*-R_{n+1}^*\le \Delta_n(t_{n+1}).
\end{equation}
Thus we would like to estimate $\Delta_n(t)$ uniformly on a bounded
interval containing both optimizers. In this section we show that
such an interval exists for all sufficiently large $n$ and give
some estimates we will need in making the comparison.

\paragraph{Choice of a minimizer.}
Let us first justify our convention in Section~\ref{model}. At
finite penalty the minimizing set is closed and convex, and is
nonempty by coercivity for $\lambda>0$ and by least squares for
$\lambda=0$. To see that the solution of minimum Euclidean norm
is measurable, add $\delta|b|^2$ to the objective. For $\delta>0$
the minimizer is unique and continuous in the data and the finite
penalty. Indeed, comparison with $b=0$ bounds the minimizers locally,
and every subsequential limit must minimize the limiting objective.
By comparison with the original minimum norm solution, the new
minimizer has at most its norm. Hence as $\delta\downarrow0$ we
converge to that solution, proving measurability.

In fact, for Gaussian designs the solution is almost surely unique
simultaneously for all responses and all positive finite penalties,
by Tibshirani~\cite[Lemmas~3 and~4]{Tib}. Indeed, positive definiteness
of $\Sigma$ gives a joint density for all entries of $X$, even though
entries in the same row need not be independent.
At zero penalty our convention can matter below full column rank,
as we will see in Proposition~\ref{w09jump}.

\paragraph{Coordinates for prediction.}
As in Section~\ref{w04:geometry}, we make the prediction loss
Euclidean by multiplying the error by $A=\Sigma^{1/2}$. In doing
so we must also transform the penalty. Write
\[
 W=\frac{(XA^{-1})^\top XA^{-1}}n,\quad
 x=\frac{A^{-1}X^\top\varepsilon}{\sqrt n},\quad h=\sqrt n A\beta,
 \quad f(w)=\|A^{-1}w\|_1 ,
\]
where $x$ without a subscript denotes the score. For $n\ge d$
we have $W\succ0$ almost surely. Substituting
$b=\beta+A^{-1}w/\sqrt n$ in the objective gives
\begin{align*}
 v&=\sqrt n A(\widehat b_n(t\sqrt n)-\beta)=v(W,x,h,t),
 \qquad Q_n(t)=\E |v|^2,\\
 v(W,x,h,t)&:=\argmin_w\{w^\top Ww/2-x^\top w+t f(h+w)\}.
\end{align*}
The optimality equations are $Wv=x-tk$ with $k\in\partial f(h+v)$.
Thus $Ak$ is a subgradient of the one-norm at $A^{-1}(h+v)$, giving
\[
 |k|\le L:=\sqrt d\|A^{-1}\|,\qquad
 |v|\le\|W^{-1}\|(|x|+tL).
\]
We will also use a lower bound. As long as the fit
is nonzero, some entry of $Ak$ is a prescribed sign, so $|Ak|\ge1$.
There is no such lower bound at the zero fit.

\paragraph{Estimates for the Gram matrix.}
For every fixed positive integer $j$ we have
$\E\|W-I\|^{2j}=O(n^{-j})$. Indeed, expanding the centered moment
of each entry, a term vanishes if any row index appears just once.
This leaves at most $j$ distinct indices, and all Gaussian moments
are finite. Moreover, the probability that $W$ lies outside any
fixed ball about $I$ is exponentially small in $n$, by applying
the exponential Markov inequality entrywise since products of
Gaussian entries have moment generating functions near zero.

For the inverse, apply the inverse Wishart diagonal formula
\cite[eq.~(40)]{DP} to $nW$, with $(m,p,r)=(d,n,j)$. Each diagonal
of $W^{-1}$ has law $n/\chi^2_{n-d+1}$ and
\[
 \E[(W^{-1})_{ii}^j]
 =\frac{n^j}{\prod_{k=1}^j(n-d+1-2k)}
 \qquad(n>d+2j-1).
\]
Bounding the operator norm by the trace thus controls every fixed
inverse moment uniformly for large $n$.

Since $\E[xx^\top\mid X]=\sigma^2W$, the bound on $|v|$ now gives an
integrable envelope for $|v|^2$ on bounded penalty intervals for large
$n$. At $t=0$ we have $v=W^{-1}x$, so
\[
 Q_n(0)=\sigma^2\E\tr(W^{-1})=\frac{\sigma^2dn}{n-d-1}
 \qquad(n>d+1).
\]
For fixed $W\succ0$, continuity of the minimizer at finite penalties
follows by the bounded subsequence argument above. Also, for each
sample the optimality equations admit the zero fit once
$t\ge |A(Wh+x)|$. To pass to expectations up to and including
infinity, observe that
$\|\widehat b_n(\lambda)\|_1\le\|\widehat b_n(0)\|_1$
for all $\lambda>0$, since least squares already minimizes the
residual sum of squares. The right hand side has finite second
moment for large $n$, so dominated convergence gives continuity of
the risk on $[0,\infty]$ and hence attainment.

\paragraph{Localization.}
We would like to rule out large $t$ even if some nonzero entries
of $\beta$ are arbitrarily small. Suppose $|h|\ge3\sigma\sqrt d$.
With probability at least $1/2$ for all sufficiently large $n$,
both $\|W\|\le2$ and $|x|\le2\sigma\sqrt d$, by concentration and
$\E|x|^2=d\sigma^2$. On this event the zero fit incurs error
$|v|=|h|$, while for any nonzero fit the bound $|Ak|\ge1$ gives
\[
 2|v|\ge t/\|A\|-2\sigma\sqrt d.
\]
In either case, if $t\ge T=8\|A\|\sigma\sqrt d$, including infinity,
we have $|v|\ge3\sigma\sqrt d$. Thus $Q_n(t)\ge 9d\sigma^2/2$ for
all such $t$, whereas eventually $Q_n(0)\le2d\sigma^2$. The fixed
gap excludes these penalties even if we allow an $o(1)$ error in
minimizing $Q_n$. Since the condition on $|h|$ continues to hold
when we add a row, we may use the same interval $[0,T]$ on both
sides of \eqref{sand}.

\subsection{Coupling two sample sizes}\label{w05sec}

In view of \eqref{sand}, we would like to understand the effect of
adding one observation with the scaled penalty $t$ held fixed. Suppose
first that we knew that the two fits would select the same set $J$ of
coordinates. Writing $A_j$ for the columns of $A$, both fitted vectors
in prediction coordinates would then belong to the span of the $A_j$
for $j\in J$. Consequently, if we measure both errors in the same
units, their components orthogonal to this span agree exactly.
Indeed, before rescaling, both components are the projection of
$-A\beta$ onto the orthogonal complement. Thus we might expect only the projection of
the error onto this span to enter the gain. For $\Sigma=I$ this is just
the contribution from the selected coordinates that we encountered in
Section~\ref{w03orthogonal}. 

Whether the two fits select the same coordinates depends on how
we couple the samples. For a given data set Garrigues and
El Ghaoui~\cite[eq.~(2) and Lemma~1]{GE} follow the fit by gradually
increasing the weight of the last observation.
If we simply append an observation to the
first sample, its contribution to the normalized score $x$ is of order
$n^{-1/2}$, whereas we wish to compute a change of order $n^{-1}$ in
the expected squared error measured in units of $1/n$. Even a small
probability of crossing a threshold could then matter. We will use the
freedom to couple the two experiments in such a way that the scores
themselves differ by only $O_{\Pp}(n^{-1})$.

To state the resulting comparison, let $u=u(h,t)=v(I,q,h,t)$, where
$q=\sigma g$ for $g\sim N(0,I_d)$. Here we have replaced the Gram
matrix and score by their limits while retaining the entire signal
$h=\sqrt n A\beta$ in the penalty. Let $P$ project orthogonally onto
the span of the $A_j$ for which $(A^{-1}(h+u))_j\ne0$, and put
\[
 F_h(t)=\E|u|^2,\qquad B_h(t)=\E|Pu|^2.
\]
In the degrees of freedom calculation we took the trace of the
projector. Here we apply it to the error itself. For instance, when
the fit vanishes, the two integrands defining $F_h$ and $B_h$ are
$|h|^2$ and zero, respectively.

The same projected error occurs in Huang's computation of a
derivative with respect to noise variance~\cite[eqs.~(47)--(49)]{Huang}.
Indeed, take his $\beta_0=A^{-1}h$, $\tau=\sigma$ and
$\alpha=t/\sigma$. On a selected set $J$ with signs $s_J$,
$A_J^\top u=\sigma((Ag)_J-\alpha s_J)$, where $A_J$ collects
the corresponding columns of $A$. Thus the first term in his
decomposition of the error is
\[
 (A_J^\top u)^\top\Sigma_{JJ}^{-1}(A_J^\top u)=|Pu|^2
\]
(with value zero for $J=\varnothing$). The question here is why
this term should give the effect of adding one row when the Gram
matrix, the score and the selected variables can all change.

\begin{proposition}\label{w05prop}
Suppose the rows are Gaussian and the errors are i.i.d., independent of
the design, centered and of variance $\sigma^2\in(0,\infty)$. For each
$T<\infty$, uniformly in $\beta\in\R^d$ and $0\le t\le T$, with
$h=\sqrt n A\beta$, we have
\begin{align}
 Q_n(t)&=F_h(t)+o(1),\label{w05level}\\
 n^2\big[R_n(t\sqrt n)-R_{n+1}(t\sqrt{n+1})\big]
   &=B_h(t)+o(1).\label{w05gain}
\end{align}
The two risks in \eqref{w05gain} use the same $\beta$. Moreover,
$\inf_{h\in\R^d,\,0\le t\le T} B_h(t)>0$.
\end{proposition}

\begin{proof}
\emph{Coupling the scores.}
The useful feature of Gaussian covariates here is that, conditional
on $\varepsilon$, the distribution of the score depends on the errors
only through their Euclidean length. In fact the same is true of the
joint distribution of the score and Gram matrix. We use the Gaussian
rotation in \cite[Section~3.2, eqs.~(11)--(12)]{Lu}. Apply an
orthogonal transformation taking $\varepsilon$ to $|\varepsilon|e_1$
to both $\varepsilon$ and the rows of $XA^{-1}$, using the identity
if $\varepsilon=0$. This preserves both $x$ and $W$, and the conditional
law of the transformed design is again that of a matrix of independent
standard Gaussians. Taking $g^\top$ to be its first row, we obtain the
representation
\[
 M=\frac1n\sum_{i=1}^n\varepsilon_i^2,\qquad
 W=\frac1n\left(gg^\top+\sum_{i=1}^{n-1}z_i z_i^\top\right),
 \qquad x=\sqrt M\,g,
\]
where $g,z_1,z_2,\ldots$ are independent standard Gaussian vectors
independent of the errors. In particular, the same $g$ occurs in $x$
and $W$.

We may now keep this first row in both experiments. Taking an additional
independent standard Gaussian vector $z$ and an independent copy $e$ of
one error, we use
\[
 M'=\frac{nM+e^2}{n+1},\qquad W'=\frac{nW+zz^\top}{n+1},
 \qquad x'=\sqrt{M'}\,g
\]
for the larger sample. Thus adding an observation changes the score
only through the change in the empirical second moment of the errors.
Since we need only the two marginal laws for each $n$, we may even
take the same $z,e$ for all $n$. The larger sample in one comparison
need not be the smaller sample in the next. By the strong law,
$W,W'\to I$ and $M,M'\to\sigma^2$ almost surely, whence almost surely
\begin{equation}\label{w05deltas}
 n(W'-W)\longrightarrow zz^\top-I,\qquad
 n(x'-x)\longrightarrow g\frac{e^2-\sigma^2}{2\sigma}.
\end{equation}

There is one further change to account for. Writing $b=\sqrt{n/(n+1)}$,
the signal in the larger experiment is $h/b$, and $|h/b-h|$ can be
arbitrarily large since we seek uniformity in $\beta$. We can avoid
perturbing the signal at all by measuring \emph{both} errors in units
of $1/\sqrt n$. Namely, with $v=v(W,x,h,t)$, put
\[
 \widetilde v=b\,v(W',x',h/b,t)=v(W',b x',h,bt).
\]
For the second equality substitute $w/b$ for the variable in the
larger sample's objective and multiply by $b^2$. The penalty becomes
$b^2t f((h+w)/b)=bt f(h+w)$. Thus the factor $b$ in front of $t$
comes entirely from the change of units, as we are using the same
scaled penalty $t$ at both sizes. The left side of \eqref{w05gain}
is now $\E\,n(|v|^2-|\widetilde v|^2)$.

\medskip
\noindent\emph{Agreement of the selected supports.}
To prove uniformity we consider arbitrary deterministic sequences
$h=h_n$ and $t=t_n\in[0,T]$. Following Ewald and Schneider~\cite[Proposition~9 and (3)]{ESC}
(see also \cite[Theorem~5(a)]{KF}),
pass to a subsequence on which $t\to t_0$ and each coordinate of
$A^{-1}h$ converges in the extended real line. This lets us treat in
the same argument coefficients that are large on the scale of the
noise and coefficients that are comparable to it. Write $D$ for the
set of diverging coordinates, $s_j$ for their eventual signs, and
$c_j$ for the remaining limits, setting $c_j=0$ on $D$. Writing
$a=A^{-1}w$, we have uniformly on bounded sets
\[
 f(h+w)-f(h)\longrightarrow
 p(w)=\sum_{j\in D}s_j a_j+
       \sum_{j\notin D}(|c_j+a_j|-|c_j|).
\]
Indeed, for $j\in D$ the sign is eventually constant throughout any
fixed ball, while on the other coordinates we use the Lipschitz
property of absolute value. The bounds of Section~\ref{prelim} keep
$v,\widetilde v,u$ in a common random ball almost surely for all
large $n$. The centered objectives converge uniformly on that ball,
so all three errors converge almost surely to the unique minimizer
$U$ of $|w|^2/2-q^\top w+t_0p(w)$.

Let $J$ consist of $D$ and those remaining coordinates with
$c_j+(A^{-1}U)_j\ne0$. The three fits thus eventually agree in sign on
$J$. To conclude that they eventually have support exactly $J$, we
still have to rule out small nonzero estimates on its complement.
We use the strict inactive inequalities as in
\cite[Lemma~4.7]{BBH}, allowing here for diverging coordinates
and a vanishing penalty. If $t_0=0$, then $U=q$ and almost surely $J$ already contains every
coordinate. Otherwise fix a candidate $J$ and signs $s_J$, and write
$A_J$ for the corresponding column matrix and $P_J$ for the orthogonal
projector onto its range. The equations
\[
 U+Ac\in\operatorname{range}(A_J),\qquad
 A_J^\top U=A_J^\top q-t_0s_J
\]
make $U$ affine in $q$ with linear part $P_J$ on this region.
For $j\notin J$, equality $|A_j^\top(q-U)|=t_0$ confines $q$ to two
hyperplanes since $(I-P_J)A_j\ne0$. There are only finitely many
choices of support and signs, so almost surely all the limiting
inactive inequalities are strict. By convergence, the corresponding
inequalities for all three fits are eventually strict as well, forcing
the coefficients in question to vanish.

\medskip
\noindent\emph{The projected error.}
On the common support, $h+v$ and $h+\widetilde v$ belong to the range
of $A_J$, and therefore so does $\widetilde v-v$. Moreover,
\[
 A_J^\top Wv=A_J^\top x-ts_J,\qquad
 A_J^\top W'\widetilde v=b(A_J^\top x'-ts_J).
\]
Multiplying the first equation by $b$ before subtracting cancels the
penalty terms. Solving on the selected subspace gives
\[
 \widetilde v-v
 =A_J(A_J^\top W'A_J)^{-1}A_J^\top
 \big[b(x'-x)-(W'-W)v-(1-b)Wv\big],
\]
with the right side interpreted as zero for empty $J$. Of the three
terms in brackets, the first two have centered limits after scaling
by $n$ and conditioning on $g$. It is the last term, coming from the
change of units, that will account for the gain. Indeed, the matrix
prefactor converges to $P_J$, so by \eqref{w05deltas} and $n(1-b)\to1/2$,
\begin{equation}\label{w05survive}
 n(|v|^2-|\widetilde v|^2)\longrightarrow
 |P_J U|^2-2U^\top P_J
 \left[g\frac{e^2-\sigma^2}{2\sigma}-(zz^\top-I)U\right].
\end{equation}
Here we used $\widetilde v+v\to2U$ and $U^\top P_JU=|P_JU|^2$.
Conditional on $g$, both $U$ and $P_J$ are fixed, while $e,z$ are
independent of $g$.

\medskip
\noindent\emph{Passage to expectations.}
We have proved eventual agreement of the supports almost surely along
our subsequence, without estimating how often they disagree at any
particular $n$. To see why no such estimate is needed, we will bound
the scaled difference in \eqref{w05survive} using only convexity, so
that the bound applies just as well when the supports disagree.

Let $G$ be the event that both Gram spectra lie in $[1/2,2]$ and
$M\ge\sigma^2/2$. On $G$ we have
\[
 |\widetilde v-v|\le 2\big(|b x'-x|+
      \|W'-W\|\,|v|+(1-b)TL\big).
\]
Indeed, write $k,\widetilde k$ for the subgradients of $f$ at $h+v$
and $h+\widetilde v$ in the optimality equations. Subtracting these
equations gives
\[
 W'(\widetilde v-v)=b x'-x-(W'-W)v+(1-b)tk-bt(\widetilde k-k).
\]
Taking the inner product with $\widetilde v-v$, we can drop the last
term by monotonicity of the subdifferential and use $|k|\le L$.

Also $|v|+|\widetilde v|$ is bounded on $G$ by a constant times
$(1+|g|)(1+\sqrt M+\sqrt{M'})$. The reason for imposing a lower bound
on $M$ is that when we multiply this estimate by the score difference
we can use
\[
 (1+\sqrt M+\sqrt{M'})|\sqrt{M'}-\sqrt M|
 \le (1+\sqrt2/\sigma)|M'-M|.
\]
Since $n|M'-M|\le M+e^2$ and $n\|W'-W\|\le2+|z|^2$ on $G$, we
obtain, for a constant $C_T$ independent of $h,n$,
\[
 n\big||v|^2-|\widetilde v|^2\big|\mathbf 1_G
 \le C_T(1+|g|^2)(1+|z|^2)(1+M+e^2).
\]
In particular we only need one power of $M$ and of $e^2$. The right
side converges in $L^1$ by independence and the $L^1$ law of large
numbers for $M$, proving uniform integrability on $G$.

On $G^c$ we use the global bound
$|v|^2\le C_T\|W^{-1}\|^2(1+|g|^2)(1+M)$ and its primed counterpart.
The factors depending on the Gaussian vectors have bounded second
moments by the inverse moment estimates and are independent of $(M,M')$.
Thus the contribution from either Gram exception is exponentially small
by Cauchy--Schwarz. For the remaining exception, applying the exponential
Markov inequality with $\E\exp(-s e^2)=1-s\sigma^2+o(s)$ as
$s\downarrow0$ gives an exponentially small probability of $M<\sigma^2/2$.
On this event $M$ is bounded and $M'\le M+e^2/(n+1)$, with $e$
independent of the event. Thus even after multiplication by $n$ the
discarded contribution tends to zero.

We may therefore take expectations in \eqref{w05survive}, obtaining
the limit $\E|P_JU|^2$. The same bounds give $\E|v|^2\to\E|U|^2$.
Since $|u|\le |q|+TL$ and $P=P_J$ eventually almost surely, dominated
convergence gives $B_h(t)\to\E|P_JU|^2$ and $F_h(t)\to\E|U|^2$
along the same subsequence. This proves both uniform estimates, since
a sequence along which either discrepancy stayed bounded away from zero
would admit the same subsequence extraction.

Finally, to bound $B_h(t)$ away from zero uniformly, it suffices to find
an event of probability bounded below on which every coordinate is
selected and $|u|\ge1$. Choose a sign vector $s$ agreeing with $A^{-1}h$
wherever nonzero. On the ball $|q-mAs|\le1$, for $m$ sufficiently large
depending only on $A,T$, the vector $w=q-tA^{-1}s$ has $|w|\ge1$ and
$A^{-1}w$ has signs $s$. Hence $A^{-1}(h+w)$ also has signs $s$, so
$u=w$ by optimality and $P=I$. The smallest Gaussian probability of
these finitely many balls is positive.
\end{proof}

\subsection*{Proof of Theorem~\ref{main}}
When $n|A\beta|^2\ge9d\sigma^2$, the localization argument of
Section~\ref{prelim} puts the optimizers at both sizes in a common
compact interval for all sufficiently large $n$. Applying
\eqref{w05gain} at the two ends of \eqref{sand}, we obtain the uniform
lower bound of order $n^{-2}$ from the positive infimum in
Proposition~\ref{w05prop}.

For a fixed $\beta\ne0$ we can say precisely why the projection costs
us nothing in the limit. In the proof above $D=S$ and $c=0$, so the
condition $U+Ac\in\operatorname{range}(A_J)$ now gives $P_JU=U$.
Moreover $U=r$ at $t_0$, the residual of Section~\ref{w04:geometry}.
Thus $F_h$ and $B_h$ both converge uniformly on compact intervals to $F$
by the same subsequence argument. Enlarging the interval to include
$t_*$, we conclude from \eqref{w05level} that $nR_n^*\to C$.
By localization and uniqueness of the minimizer of $F$, we have
$R_n(\lambda_n)-R_n^*=o(n^{-1})$ exactly when
$\lambda_n/\sqrt n\to t_*$. In particular, both optimizers in
\eqref{sand} converge to $t_*$, so \eqref{w05gain} gives the common
limit $C$ for the two bounds on $n^2(R_n^*-R_{n+1}^*)$.

\subsection{A coefficient on the scale of the noise}

In passing to a fixed signal in the preceding argument we have lost
the distinction between $F_h$ and $B_h$. To see why we needed both,
let us interpolate between the two examples of
Section~\ref{w03orthogonal} by taking the second coefficient to be
equal to a positive multiple of $1/\sqrt n$. The scaled risk and
scaled gain in units of noise variance, which for a fixed signal
both converged to the expected number of coordinates selected in
the limiting problem, will now lie on opposite sides of this number.
The scalar law for such a moving coefficient is classical
\cite[Theorem~5]{PL}. The point here is to compare the two risks
at the \emph{same} coefficient.

\begin{samepage}
\begin{corollary}\label{w03:crossover}
Under the assumptions of Proposition~\ref{w05prop}, take $\Sigma=I_2$,
$b\ne0$ and $a\ge0$. In the comparison starting at $n$, let
$\beta^{(n)}=(b,a\sigma/\sqrt n)$ be the signal at \emph{both}
sample sizes. With $\rho,p$ as in Section~\ref{w03orthogonal}, put
\[
 L_a(z)=1+z^2+\rho(a,z),\qquad
 z_a=\argmin_{z\ge0}L_a(z).
\]
The minimizer is unique and decreases strictly from $z_0$ to zero as
$a$ increases. Writing the signal explicitly in the oracle risks,
we have
\begin{align*}
 \frac{n}{\sigma^2}R_n^*(\beta^{(n)})
   &\longrightarrow L(a):=L_a(z_a),\\
 \frac{n^2}{\sigma^2}
   \big[R_n^*(\beta^{(n)})-R_{n+1}^*(\beta^{(n)})\big]
   &\longrightarrow G(a):=L(a)-a^2[1-p(a,z_a)].
\end{align*}
For every $a>0$ the expected number of selected coordinates in the
limiting experiment lies strictly between the two limits,
\[
 G(a)<1+p(a,z_a)<L(a).
\]
\end{corollary}
\end{samepage}

\begin{proof}
Let us first verify that $z_a$ is well defined. The stationary
equation for $L_a$ is
\begin{equation}\label{w03:stationary}
 z[1+p(a,z)]=\phi(z-a)+\phi(z+a).
\end{equation}
Subtracting the right side from the left and dividing by $\phi(z)$
gives the strictly increasing function
$\partial_z\rho(a,z)/(2\phi(z))$ of Section~\ref{w03orthogonal}
plus $z/\phi(z)$, also strictly increasing. The sum is negative at
zero and positive at one since $2\phi(0)<1$. Moreover, before the
division, the derivative of the difference with respect to $a$ is
$a[\phi(z-a)+\phi(z+a)]$. Thus increasing $a$ strictly decreases the
unique root, which tends to zero by \eqref{w03:stationary}.

The reason for keeping the superscript $(n)$ in the second risk is
that the second coefficient, in noise units, changes from $a$ to
$a\sqrt{1+1/n}$ when we add the observation. In particular, at both
sizes this coordinate has a finite limit in noise units, while the
first diverges in absolute value. Since $\Sigma=I_2$, each coordinate
contributes to $F_h(\sigma z)/\sigma^2$ precisely its scalar risk
in \eqref{w03risk}. To compute $B_h(\sigma z)/\sigma^2$ we retain
only the two tail integrals there, as the projection $P$ removes the
error on every omitted coordinate. Thus the first coordinate contributes
$1+z^2$ in the limit to both quantities, uniformly for bounded $z$
by Gaussian tails. By continuity the contributions of the second
coordinate converge with the same uniformity to $\rho(a,z)$ and
$\rho(a,z)-a^2[1-p(a,z)]$, respectively.

As $b\ne0$, localization applies at both sizes. It follows from
\eqref{w05level} and uniqueness of the minimizer of $L_a$ that both
optimal thresholds in noise units converge to $z_a$, giving the first
limit. Applying \eqref{w05gain} at the two ends of \eqref{sand} now
gives the second.

\begin{figure}[!tbp]
 \centering
 \includegraphics[width=.97\linewidth]{figures/crossover.pdf}
 \caption{Dependence on the second coefficient in noise units.
 The upper panel shows the optimal threshold $z_a$. In the lower
 panel the solid and dashed curves give the limiting scaled risk
 $L(a)$ and gain $G(a)$, respectively. The shaded region has
 height $a^2[1-p(a,z_a)]$. We hold the signal fixed \emph{within}
 each pair of sample sizes and compute all three curves from the
 scalar integrals without simulation.}
 \label{fig:crossover}
\end{figure}

It remains to compare these limits with $1+p(a,z_a)$, since in
the limiting experiment the first coordinate is always selected and
the second is selected with probability $p(a,z_a)$. Put $z=z_a$ and
$p=p(a,z)$. Integrating the two tails in \eqref{w03risk} by parts
and using \eqref{w03:stationary} to cancel the terms involving
$z^2(1+p)$, we obtain
\begin{align*}
 1+p-G(a)&=a[\phi(z-a)-\phi(z+a)],\\
 L(a)-(1+p)&=a^2(1-p)-a[\phi(z-a)-\phi(z+a)]\\
            &=a\int_{-z}^z y\phi(y-a)\,dy .
\end{align*}
For $a>0$ the first expression is positive since $z>0$. Pairing the
terms at $y$ and $-y$ in the integral gives the same conclusion for
the second, since $\phi(y-a)>\phi(-y-a)$ for $y>0$.
\end{proof}

Figure~\ref{fig:crossover} shows how we recover the two answers from
Section~\ref{w03orthogonal}. At $a=0$ both limits equal $1.663$ to
three decimal places, while as $a\to\infty$ both tend to $2$ by
Gaussian tails. In between, the gap is precisely the contribution to
the expected squared error in noise units from samples on which we set
the second coefficient to zero. For instance, when the coefficient is
one standard error from zero, bisection of \eqref{w03:stationary} on
$[0,1]$ gives $z_1\approx0.258$ and
\[
 G(1)\approx1.753,\qquad 1+p(1,z_1)\approx1.875,\qquad
 L(1)\approx1.878 .
\]

\section{A risk expansion for Gaussian errors}
\label{w06faces}

One convenience of the proof of Theorem~\ref{main} was that we never
had to estimate the rate at which the optimal scaled penalty approaches
$t_*$. Suppose now that we would like to do this as well. We will give
a second proof for fixed $\beta$, assuming this time that the errors
are Gaussian. The idea is to condition on the design and expand the
conditional risk as a function of the Gram matrix. For this to be useful in locating the
minimum, we will need the expansion to hold even after differentiating
with respect to the penalty, including at zero.

\begin{samepage}
\begin{proposition}\label{expansion}
For Gaussian errors and fixed $\beta\ne 0$ there is a smooth function $H$ such that for
every fixed $T<\infty$,
\begin{equation}\label{w06exp}
 Q_n(t)=F(t)+\frac{H(t)}n+O(n^{-2})
 \qquad\text{in } C^2[0,T].
\end{equation}
Here and below derivatives at zero are from the right.
For all sufficiently large $n$ the optimal scaled penalty $t_n$ is
unique. If $s<d$, then
\begin{equation}\label{w06move}
 t_n=t_*-\frac{H'(t_*)}{n F''(t_*)}+O(n^{-2}).
\end{equation}
For every support we have
\[
 R_n^*=\frac Cn+\frac{H(t_*)}{n^2}+O(n^{-3}),
 \qquad
 R_n^*-R_{n+1}^*=\frac{C}{n^2}+O(n^{-3}).
\]
\end{proposition}
\end{samepage}

\subsection{Integrating over coefficients and subgradients}

Return to the original coordinates and put
\[
 a=\sqrt n\,\beta,\qquad G=X^\top X/n,\qquad
 z=X^\top\varepsilon/\sqrt n,\qquad
 w=\sqrt n(\widehat b_n(t\sqrt n)-\beta).
\]
Thus $G=AWA$, $z=Ax$ and $v=Aw$ in Section~\ref{prelim}.
Take $n\ge d$, so $G\succ0$ almost surely, and write $p_G$ for
the density of the conditional law $z\mid X\sim N(0,\sigma^2 G)$.

To compute $J_a(G,t)=\E[w^\top\Sigma w\mid X]$, we might partition
score space according to the support and signs of the fit. But these
regions move with both $G$ and $t$. Zhou's estimator
augmentation~\cite{Zhou} gives us fixed regions instead. Indeed,
consider the optimality condition
\[
 z=Gw+t\eta,\qquad \eta\in\partial\|a+w\|_1 .
\]
In Figure~\ref{fig:w04kkt} the first fitted coefficient is positive
and the second zero. Given the fit, we know $z_1=2w_1+t$, while
$z_2=w_1/2+t\eta_2$ can vary over an interval of length $2t$.
Using $\eta_2$ in place of $z_2$ lets us integrate over $[-1,1]$
for every $t>0$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/kkt.pdf}
\caption{The change of variables in \eqref{w06box} for
$a=(1,0)$, $G_{11}=2$, $G_{22}=1$ and $G_{12}=G_{21}=1/2$.
We take the first fitted coefficient positive and the second zero,
showing the portion $-1<w_1\le 2$ and including its boundary for
clarity. The marked segments correspond to $w_1=1$ with $\eta_2$
running from $-1$ to $1$. Although $w_2$ stays zero, the resulting
segment in score space has length $2t$. Varying $t$ changes the
area on the right while leaving the region on the left fixed.}
\label{fig:w04kkt}
\end{figure}

Fix a fitted support $B$ and signs $\xi\in\{-1,1\}^B$. Put
$I=B^c$, $w_I=-a_I$ and $\eta_B=\xi$. For $t>0$, Zhou's
joint density~\cite[Theorem~1, (2.7) and (2.9)]{Zhou} gives the
contribution to $J_a(G,t)$ as
\begin{equation}\label{w06box}
 \det(G_{BB})\,t^{|I|}
 \int_{\xi_j(a_j+w_j)>0\ (j\in B)}
 \int_{[-1,1]^I}
 (w^\top\Sigma w)\,p_G(Gw+t\eta)\,d\eta_I\,dw_B .
\end{equation}
In Zhou's notation we take unit weights, $\lambda=t/\sqrt n$,
$U=z/\sqrt n$ and $\widehat\beta_B=(a_B+w_B)/\sqrt n$.
Thus the factor $n^{d/2}$ from the score density cancels
$n^{-|I|/2}$ from the determinant and $n^{-|B|/2}$ from the
active coefficients.
Compare also the conditional density
in Ewald and Schneider~\cite[Proposition~6]{ES} given the signed support,
with each $\lambda_j=t\sqrt n$.
We take empty determinants and zero-dimensional volumes to be one,
so that $B=\varnothing$ accounts for the atom at the zero fit.
At $t=0$ the full support terms alone give the
least squares integral, with $t^0=1$. Terms vanishing at zero
can still contribute to derivatives there.

For the local problem, fix $\eta_S=\sign(\beta_S)$ and keep the
same $G$ and score law. To obtain its risk $J(G,t)$, sum
\eqref{w06box} over $B\supseteq S$ with $\xi_S=\eta_S$, now
allowing all $w_S\in\R^S$ and recalling that $a_{S^c}=0$. Indeed, for
$t>0$ strict convexity still determines $w$ and hence $\eta$ uniquely, and the map
$(w_B,\eta_I)\mapsto Gw+t\eta$ still has Jacobian determinant
$\det(G_{BB})t^{|I|}$ on the corresponding region.
We keep $\Sigma$ in the loss throughout, so $J(\Sigma,t)=F(t)$.

\subsection{The cost of freezing the signs}

The domains in \eqref{w06box} no longer depend on $G$ or $t$, but
they do still depend on $n$ through $a$. We show that replacing
$J_a$ by $J$ removes this dependence at exponentially small cost.

First restrict $G$ to a small closed ball about $\Sigma$ in the
positive definite cone and take $0\le t\le T$. The integrand in
\eqref{w06box}, including its prefactor, and any fixed number of
mixed derivatives in $G,t$ are bounded by
\[
 c_1(1+|w|)^k\exp(-c_2|w|^2)
\]
for positive constants independent of $a$. Indeed
$|Gw+t\eta|\ge\lambda_{\min}(G)|w|-T\sqrt d$, and differentiating
the Gaussian density costs only polynomial factors on this ball.
Absorbing the polynomial into half the exponential gives an integrable
bound in $w_B,\eta_I$ uniformly in the fixed coordinates $w_I$.
This justifies differentiation under the integral, including at
$t=0$ since $t^{|I|}$ is a polynomial.

Now, a term in $J_a$ which is absent from $J$ must omit a coordinate
in $S$ or give it the wrong sign. Conversely, the extra region in a
term of $J$ comes from dropping a sign restriction on $S$. In either
case we have
\[
 |w|\ge\sqrt n\min_{j\in S}|\beta_j|.
\]
Reserving part of the Gaussian exponential for this tail gives
$J_a-J=O(e^{-cn})$ on the ball for some $c>0$, with the same estimate
for the derivatives. This explains why, for instance, we could not
have treated the second coefficient in Corollary~\ref{w03:crossover}
as having a known sign.

We must also check that the derivatives of $J_a$ cannot grow too
quickly on the rare designs where $G$ is nearly singular. Write
$D=\|G^{-1}\|$ and $M=\|G\|$. After up to two $t$ derivatives in
\eqref{w06box}, the factors outside the Gaussian exponential are
bounded by a polynomial in $1+D,1+M,1+|w|$. Since
$|Gw+t\eta|\ge |w|/(2D)$ for $|w|>2DT\sqrt d$, we can bound the
exponential by
\[
 \mathbf{1}_{\{|w|\le 2DT\sqrt d\}}
 +\exp\!\left(-\frac{|w|^2}{8\sigma^2 D^2 M}\right).
\]
The integral is thus bounded by a polynomial in $1+D,1+M$ uniformly
in $a$. For the first term use the radius bound, and for the second
rescale $w$ by $D\sqrt M$ and take the supremum in the fixed
coordinates after absorbing the polynomial. Since $G=AWA$, the Gram
moment estimates of Section~\ref{prelim} give uniformly bounded second
moments of these bounds for large $n$. We may therefore differentiate
under the design expectation. By Cauchy--Schwarz and exponential
concentration, discarding the complement of the ball costs
$O(e^{-c'n})$ in $C^2[0,T]$.

\subsection{Averaging and minimizing}

It remains to average $J(G,t)$ over $G$ in this ball. For an
independent design row $\widetilde x$ viewed as a column, put
$Y=\widetilde x\widetilde x^\top-\Sigma$. We claim that the coefficient
in \eqref{w06exp} is
\begin{equation}\label{w06H}
 H(t)=\tfrac12\E D_G^2 J(\Sigma,t)[Y,Y].
\end{equation}
Fischer and Heuer~\cite[eqs.~(50)--(52) and Appendix~L]{FH} use
quadratic approximations of this type for one and two coefficients.
Here we need to bound the error even after differentiating twice.
Although only the quadratic term enters \eqref{w06H}, we expand
$J(G,t)$ about $\Sigma$ through degree three. Indeed, bounding the
cubic term in absolute value would only give an error of order
$n^{-3/2}$. Instead, restore the complement of the ball in the Taylor
polynomial at exponentially small cost by the same moment bounds.
Then $G-\Sigma$ is an average of $n$ independent centered copies of
$Y$. The linear term averages to zero, the quadratic gives $H(t)/n$,
and in the cubic only triples with all three indices equal survive,
giving $O(n^{-2})$. The expected remainder is also $O(n^{-2})$ by
the fourth moment of $G-\Sigma$ and the uniform derivative bounds on
the ball. All of this applies after up to two $t$ derivatives as well,
proving \eqref{w06exp}. As a check, at $t=0$ the least squares identity
$Q_n(0)=\sigma^2dn/(n-d-1)$ gives $H(0)=\sigma^2d(d+1)$.

Choose $T>t_*$ large enough for localization. By the strong convexity
proved in Proposition~\ref{w04:cost} and \eqref{w06exp}, $Q_n''$ is
bounded above and bounded away from zero on $[0,T]$ for all large $n$.
Thus the minimizer $t_n$ is unique, and $t_n\to t_*$ by uniform
convergence. Since $F'(t_*)=0$ even in the dense case, we have
$Q_n'(t_*)=O(n^{-1})$. The lower curvature bound together with
$Q_n(t_n)\le Q_n(t_*)$ then gives $|t_n-t_*|=O(n^{-1})$.

When $s<d$ we have $t_*>0$, so the minimizer is eventually interior.
Expanding $0=Q_n'(t_n)$ about $t_*$ gives \eqref{w06move} by the
smoothness of $F,H$ proved above. For either support regime, moving
from $t_*$ to $t_n$ changes $Q_n$ by only $O(n^{-2})$ by Taylor's
theorem. Hence the entire term of order $n^{-2}$ in $R_n^*$ is already
determined by evaluating the risk at $t_*$. Substitution in
\eqref{w06exp} and subtraction at consecutive sizes give the two risk
formulas, proving the fixed-model gain without coupling the samples.

\subsection{The optimal penalty for a dense signal}\label{w07dense}

In proving Proposition~\ref{expansion} we could afford to disregard the event
that the fit gets the sign of a nonzero coefficient wrong. Suppose
now that \emph{all} the coefficients are nonzero. If we replace the
absolute values by the linear functions given by the true signs, then,
conditional on $X$, penalization simply translates the least squares
estimate by a deterministic vector. As the least squares estimate is
conditionally unbiased, this can only increase its risk. Thus, to
understand why we might prefer a positive penalty at all, we have to
return to precisely the events we discarded.

We will see that the two risk curves, which agree at $t=0$, already
differ in their right derivatives there. Write $D=\Sigma^{-1}$ and put
\[
 \alpha=\sign(\beta)^\top D\sign(\beta),\qquad
 \rho_j=1+\frac{\beta_j^2}{\sigma^2D_{jj}},\qquad
 \rho=\min_j\rho_j .
\]
Since $1/D_{jj}$ is the conditional variance of the $j$th feature
given all the others, $\rho_j-1$ measures the signal-to-noise ratio
due to the part of that feature which the others cannot predict.

\begin{proposition}\label{w07prop}
With Gaussian errors and full support, for all sufficiently large $n$
the optimal summed-loss penalty $\lambda_n^*$ is strictly positive and
finite. It satisfies
\[
 \lambda_n^* \sim
 \frac{\sigma\sqrt{2n/\pi}}{\alpha}\,
 \rho^{-(n-d-2)/2}
 \sum_{j:\,\rho_j=\rho}\sqrt{D_{jj}} .
\]
The improvement over least squares satisfies
$R_n(0)-R_n^*\sim \alpha(\lambda_n^*)^2/n^2$.
\end{proposition}

In particular, while the limiting risk for a dense signal is always
minimized at $t_*=0$, the rate at which the penalty goes to zero is
determined by the smallest of these conditional signal-to-noise ratios.

For one coefficient both equivalents are already suggested by
Fischer and Heuer~\cite[eq.~(39) and Appendix~D, (133)--(141)]{FH}.
Their $M\lambda$ is our $\lambda$. Substituting a scaled $\chi_n^2$
law for the sum of squares in their quadratic approximation gives
the same prefactors. We need to show that the global minimum is
indeed located by this approximation as $n$ grows, and to account
for the dependence between columns.

\begin{proof}
Recall that $F(t)=d\sigma^2+\alpha t^2$. By \eqref{w06exp} we
therefore have $Q_n''(t)=2\alpha+O(n^{-1})$ uniformly on the interval
to which we localized the optimum. To locate the minimum of a curve
with this curvature it remains to find its slope at zero. As we will
see, this slope is exponentially small, so even the $O(n^{-2})$ error
in \eqref{w06exp} for the first derivative is too large. We instead
compute $Q_n'(0+)$ exactly.

Recall that $G=X^\top X/n$ and $a=\sqrt n\,\beta$. Put $\widehat D=G^{-1}$ and write $w_t=\sqrt n(\widehat b_n(t\sqrt n)-\beta)$.
Then $w_0\mid X\sim N(0,\sigma^2\widehat D)$ and
\[
 w_t=w_0-t\widehat D\eta_t,\qquad
 \eta_t\in\partial\|a+w_t\|_1 .
\]
Thus $|w_t-w_0|\le t\sqrt d\,\|\widehat D\|$. As every coordinate of $a+w_0$
has a density, almost surely $\eta_t\to\sign(a+w_0)$ as $t\downarrow0$.
For $0<t\le1$ the absolute difference quotient of the loss
$w_t^\top\Sigma w_t$ at zero is at most
$\|\Sigma\|\sqrt d\,\|\widehat D\|(2|w_0|+\sqrt d\,\|\widehat D\|)$,
which is integrable for large $n$ by the moment bounds on $\widehat D$.
We may therefore differentiate under the expectation.

The advantage of taking the derivative at zero is that the only
signs we need are those of the least squares fit. Let $p_j$ be the
conditional density of $(w_0)_j$ given $X$. Regressing $w_0$ on
$(w_0)_j$ and integrating the normal density on either side of $-a_j$
gives
\[
 \E\big[w_0\sign(a_j+(w_0)_j)\mid X\big]
   =2\sigma^2 \widehat D e_j p_j(-a_j).
\]
Consequently
\begin{align}
 \ell_n &:=-\tfrac12 Q_n'(0+)
 =\E\big[w_0^\top\Sigma \widehat D\sign(a+w_0)\big] \notag\\
 &=2\sigma^2\sum_{j=1}^d
   \E\big[(\widehat D\Sigma \widehat D)_{jj}\, p_j(-a_j)\big]>0 .
 \label{w07slope}
\end{align}
This proves that the right derivative is strictly negative. To
determine its size we must take some care in averaging over $X$.
Indeed, the conditional variance $\sigma^2 \widehat D_{jj}$ occurs in the
exponent of the normal density evaluated at $-a_j=-\sqrt n\,\beta_j$,
so concentration of $G$ near $\Sigma$ alone will give little
information about this expectation.

Fix $j$ and permute it to the first position. Regress the corresponding
column of $X$ on the remaining matrix $X_{-j}$. Let $\gamma$ and
$\widehat\gamma$ denote the population and sample regression coefficients,
$\tau=1/D_{jj}$ the population residual variance, and $r_j$ the residual
sum of squares divided by $n$. By the Schur complement formula,
\[
 \widehat D e_j=r_j^{-1}\binom{1}{-\widehat\gamma},\qquad
 (\widehat D\Sigma \widehat D)_{jj}=r_j^{-2}\big[
 \tau+(\widehat\gamma-\gamma)^\top
 \Sigma_{-j,-j}(\widehat\gamma-\gamma)\big].
\]
The two factors in the last expression are independent. Indeed,
conditional on $X_{-j}$ the fitted and residual parts of the Gaussian
regression error are independent, and the conditional law of
$nr_j/\tau$ is $\chi^2_\nu$ with $\nu=n-d+1$, regardless of $X_{-j}$.
Also $\widehat\gamma$ has conditional mean $\gamma$ and covariance
$\tau(X_{-j}^\top X_{-j})^{-1}$. Thus the expectation of the bracket
is $\tau$ plus the least squares prediction risk in dimension $d-1$,
or $\tau(1+(d-1)/(n-d))=\tau(n-1)/(n-d)$. For $d=1$ the bracket is
simply $\tau$.

It remains to average $r_j^{-2}p_j(-a_j)$. Since $\widehat D_{jj}=1/r_j$,
\[
 p_j(-a_j)=\frac{\sqrt{r_j}}{\sigma\sqrt{2\pi}}
           \exp\!\left(-\frac{n\beta_j^2 r_j}{2\sigma^2}\right).
\]
In the integral against the density of $nr_j/\tau$, the factor
$r_j^{-2}\sqrt{r_j}=r_j^{-3/2}$ changes the power from $\nu/2-1$
to $(\nu-3)/2-1$, and the exponential changes the rate from $1/2$
to $\rho_j/2$.

Substituting the resulting gamma integral in \eqref{w07slope} gives
\[
 \ell_n=\sigma\sqrt{\frac{2}{\pi}}\,
 \frac{n-1}{n-d}\left(\frac n2\right)^{3/2}
 \frac{\Gamma((\nu-3)/2)}{\Gamma(\nu/2)}
 \sum_{j=1}^d \sqrt{D_{jj}}\,\rho_j^{-(\nu-3)/2}.
\]
By Stirling's formula the prefactor multiplying the sum tends to
$\sigma\sqrt{2/\pi}$, and only the terms with $\rho_j=\rho$
contribute to leading order.

Finally $t_n=\lambda_n^*/\sqrt n\to0$, while \eqref{w07slope}
excludes zero itself. Thus $Q_n'(t_n)=0$ for all sufficiently large
$n$. Integrating our curvature estimate once and twice from $t_n$
back to zero gives, respectively,
\[
 2\ell_n=(2\alpha+O(n^{-1}))t_n,\qquad
 Q_n(0)-Q_n(t_n)=(\alpha+O(n^{-1}))t_n^2 .
\]
Recalling that $\nu-3=n-d-2$ gives both claims.
\end{proof}

Returning to our example with $\Sigma=I$ and $\beta=(b,b)$ for
fixed $b\ne0$, we obtain
\[
 \lambda_n^*\sim \sigma\sqrt{2n/\pi}\,
 (1+b^2/\sigma^2)^{-(n-4)/2}.
\]
Compare this with the orthogonal approximation
\cite[eq.~(93)]{FH}. In fact if $z_n$ is the optimal threshold in
noise units in the orthogonal example, then $az_n\to0$ for
$a=\sqrt n\,|b|/\sigma$ by \cite[Lemma~10]{WM}. Thus
$z_np(a,z_n)=\phi(z_n-a)+\phi(z_n+a)\sim2\phi(a)$ and $p(a,z_n)\to1$.
The exponential factor there is $\exp(-nb^2/(2\sigma^2))$.
Averaging over the design has changed even the exponential rate.

If we replace the second $b$ by zero, the calculation of the slope
in \eqref{w07slope} still applies, but now $\rho_2=1$. The second
summand then has no exponentially small factor, as we would expect
from the strictly negative derivative of $F$ at zero in this case.

\paragraph{Accuracy of tuning.}
One might ask how accurately we must tune the penalty if we want
the resulting excess risk to be negligible compared with the gain
from one more observation. For Gaussian errors we can answer this
question in the same way for every support. Indeed, $t_n$ is an
interior minimizer for large $n$, by Proposition~\ref{w07prop} in
the dense case and since $t_*>0$ in the sparse case. Taylor's theorem
and the curvature bounds of Section~\ref{w06faces} then give
\[
 R_n(t\sqrt n)-R_n^*\asymp \frac{(t-t_n)^2}{n}
\]
uniformly on a fixed interval $[0,T]$ large enough for localization,
with positive comparison constants depending on the model and $T$.
Thus, by localization, the excess is $o(n^{-2})$ if and only if
$t=t_n+o(n^{-1/2})$. Since $t_n-t_*=O(n^{-1})$, in terms of the
original penalty this is simply $\lambda=t_*\sqrt n+o(1)$.

\paragraph{A numerical example.}
In particular, for a dense signal we may use least squares and lose
very little on the scale of the gain from one observation. To see how
small the loss can be, take one standard normal feature, unit
coefficient and unit noise variance. At $n=64$ our numerical estimates
are
\[
 \lambda_{64}^*\approx 4.05\cdot10^{-9},\qquad
 R_{64}(0)-R_{64}^*\approx 4.42\cdot10^{-21}.
\]
Here we compare two penalties at size $64$, keeping the sample size
fixed throughout. The difference is too small to recover by directly
subtracting the two risks in ordinary double precision. We conditioned
on the squared column length, used the scalar normal tail formulas of
Section~\ref{w03orthogonal} and averaged against the chi-square law.
To compute the saving we integrated the negative risk derivative from zero to
the numerical minimizer.

\section{How many observations suffice?}
\subsection{A bound in terms of the signal variance}\label{w11sec}

Let us consider again the two-dimensional example, this time with
$\beta=(b,b')$, where $b\ne0$ is fixed and $b'$ is very small.
For each fixed $b'\ne0$ the calculation of Section~\ref{w07dense}
applies. But, as $b'$ tends to zero, the exponential rate in that
calculation degenerates. If we were to use the expansion of
Section~\ref{w06faces} to determine how many observations suffice
for strict improvement, we would likewise have to contend with the
probability of missing the sign of $b'$.

We have already seen in Theorem~\ref{main} that this difficulty can
be avoided. With Gaussian errors we can give an explicit bound, in
which even the dependence on the design covariance is only through
the variance of the signal $x_0^\top\beta$.

\begin{proposition}\label{w11prop}
Under Gaussian design and independent Gaussian noise, if
\[
 n\ge 10^5d^3,\qquad n\beta^\top\Sigma\beta\ge9d\sigma^2,
 \qquad\text{then}\qquad
 R_n^*-R_{n+1}^*\ge\frac{\sigma^2}{64n(n+1)}.
\]
\end{proposition}

For instance, if $\Sigma=I_2$ in the above example, we may use
$b^2$ in place of $b^2+(b')^2$ in the sufficient condition,
simultaneously for all $b'$, including zero. The numerical bound
on $n$ is quite conservative.

We give the proof in Appendix~\ref{detailbound}. Let us indicate how
we can dispense with knowing the signs. Measuring both errors in
units of $1/\sqrt n$, we first increase the signal in noise units
while keeping the normalized Gram matrix fixed. As in the orthogonal
calculation, we would like to lower bound the contribution to the
error from the selected coordinates. We do so by integrating by parts
against the Gaussian score, using an inner product with the fitted
vector which varies continuously even when the selected support
changes. It remains to account for the change in the Gram matrix.
Here we change variables in the score integral so as to keep the
fitted error fixed, and use two conditional moments of the design
with one row deleted to bound the resulting change in density.

\subsection{Monotonicity at every sample size in dimension one}\label{scalar}

The sufficient sample size of Proposition~\ref{w11prop} may be quite
large even in dimension one. In this case, however, we can dispense
with the lower bound on $n$ entirely.

\begin{proposition}
With $d=1$, $\beta\ne0$ and independent Gaussian errors,
$R_{n+1}^*<R_n^*$ for every $n\ge1$.
\end{proposition}

In the scalar ridge calculation of Dusini and Patil~\cite[Proposition~E.14]{DP},
one penalty minimizes the conditional risk for every realization of
the design. We will use a different property of the conditional risk.
Fix a penalty optimal in expectation at size $n$, and regard its
conditional risk as a function of the squared length of the design
column. We will show that this function crosses its own mean just
once, from above. Adding an observation then gives relatively more
weight to the part of the curve below the mean, which already suffices
for strict improvement before we retune.

\begin{proof}
By symmetry we may take the signal positive. Write
\[
 s_0=\frac{|\beta|\sqrt{\Sigma_{11}}}{\sigma},\qquad
 \ell=\frac{\lambda}{\sigma\sqrt{\Sigma_{11}}},\qquad
 q=\frac{X^\top X}{\Sigma_{11}}\sim\chi_n^2 .
\]
By completing the square as in Section~\ref{w03orthogonal}, the
conditional risk in units of $\sigma^2$ is
\[
 r(q,\ell)=\E\big[(\eta_{\ell}(Y)/q-s_0)^2\mid q\big],\qquad
 Y=s_0q+\sqrt q\,Z,\quad Z\sim N(0,1)
\]
with $Z$ independent of $q$. At $\ell=0$ we have $r(q,0)=1/q$.
For $0<\ell<\infty$, the absolute error is at most
$|Z|/\sqrt q+\ell/q$, so $r(q,\ell)$ is continuous for $q>0$ by
local domination and tends to zero as $q\to\infty$. At the other
endpoint $r(q,\ell)\to s_0^2$ as $q\downarrow0$. Indeed, for small
$q$ the absolute value of the estimate is at most
$(s_0+|Z|/\sqrt q)\mathbf1_{\{|Z|>\ell/(2\sqrt q)\}}$, which tends
to zero in mean square by Gaussian decay.

We would like to compare $r(q,\ell)$ to a constant as we vary $q$.
The difficulty is that $q$ enters both the law of $Y$ and the
estimator $\eta_\ell(Y)/q$. To separate these dependences, we first
condition on the absolute score $y=|Y|$. Given $q$, its density is
\[
 f_q(y)=\sqrt{2/(\pi q)}\,e^{-s_0^2q/2-y^2/(2q)}\cosh(s_0 y)
 \quad(y>0),
\]
whereas the conditional mean of $\sign(Y)$ given $y,q$ is
$\tanh(s_0 y)$, independent of $q$. Write $\E_q$ for expectation
against $f_q$ and put
\[
 A_0(y)=s_0 y\tanh(s_0 y),\qquad
 D_{\ell}(y)=(1-\ell^2/y^2)\mathbf1_{\{y>\ell\}} .
\]
Then $\E_q A_0=s_0\E[Y\mid q]=s_0^2q$. We claim that the improvement
over the zero estimator satisfies
\[
 q(s_0^2-r(q,\ell))=\E_q[D_{\ell}(y)(A_0(y)-1)].
\]
In particular, on the right all dependence on $q$ is in the density.

Indeed, writing $z=(y-\ell)_+$ and expanding the square, we obtain
$\E_q[2s_0 z\tanh(s_0 y)-z^2/q]$ on the left. To remove $q$ from
the last term, use $f'_q=(s_0\tanh(s_0 y)-y/q)f_q$ and integrate
$z^2/y$ against $f'_q$ by parts. The boundary terms vanish and
$(z^2/y)'=D_\ell$ almost everywhere, giving
\[
 \E_q[z^2/q]=\E_q\big[D_\ell(y)+s_0(z^2/y)\tanh(s_0y)\big].
\]
The claim follows since $2z-z^2/y=yD_\ell(y)$.

As a first consequence, choosing $\ell$ large enough that
$A_0(\ell)>1$ improves strictly on the zero estimator at every $q$.
A minimizer of the unconditional risk exists on $[0,\infty]$ by
Fatou's lemma and pointwise continuity of the loss. Thus the optimal
risk $c=R_n^*/\sigma^2$ satisfies $0<c<s_0^2$, since every finite
threshold leaves nondegenerate tails.

Fix such an optimal $\ell$. By the two identities above,
\[
 q(r(q,\ell)-c)=\E_q\!\left[A_0(y)
 \left(1-c/s_0^2-D_{\ell}(y)(1-1/A_0(y))\right)\right].
\]
Denote the integrand by $H(y)$. It changes sign exactly once, from
positive to negative, say at $y_0$. Indeed, the product subtracted
in parentheses is nonpositive up to $\max(\ell,A_0^{-1}(1))$ and
thereafter increases strictly to one.

For $q'>q$ the ratio $v(y)=f_{q'}(y)/f_q(y)$ is strictly increasing
in $y$. Thus, whenever $\E_q H\le0$,
\[
 \E_{q'}H=v(y_0)\E_q H+\E_q[(v(y)-v(y_0))H(y)]<0,
\]
since the integrand in the second term is negative on both sides
of $y_0$. By continuity and the limits at zero and infinity,
$r(q,\ell)-c$ therefore also changes sign exactly once, from positive
to negative, say at $q_0$.

We can now apply the same argument once more, this time to the
distribution of $q$. The density ratio of $\chi_{n+1}^2$ to $\chi_n^2$
is $w(q)=c_n\sqrt q$ for a positive constant $c_n$. Using the same
$\ell$ at size $n+1$ and recalling that $\E_{\chi_n^2}[r(q,\ell)-c]=0$,
we obtain
\[
 R_{n+1}^*/\sigma^2-c\le
 \E_{\chi_n^2}[(w(q)-w(q_0))(r(q,\ell)-c)]<0 .
\]
Both expectations are finite by boundedness for $\ell>0$. If
$\ell=0$, finiteness of the optimum forces $n>2$, which likewise
suffices.
\end{proof}

\subsection{A strict increase below full column rank}
\label{w09finite}

In the scalar Gaussian model we could always improve on $\lambda=\infty$
by taking a large enough finite penalty. In higher dimensions both endpoints of
the penalty range play a role. First, can the risk of minimum norm
least squares go up so much in one step that even retuning the Lasso
fails to make up the difference?

\begin{proposition}\label{w09jump}
With independent Gaussian errors, take $d=4096$, $\Sigma=I$, $\beta=\mathbf 1$ and $\sigma^2=1/d$. Then
\[
 R_{d-2}^*=3-2/d<3<4<R_{d-1}^*.
\]
\end{proposition}

\begin{proof}
Apply Belkin, Hsu and Xu \cite[Theorem~1]{BHX} with all $d$ features,
subtracting $1/d$ for the noise in their test response. This gives
\[
 R_{d-2}(0)=d\big(1-(d-2)/d\big)+(d-2)/d=3-2/d,
 \qquad R_{d-1}(0)=\infty.
\]

For $m=d-2,d-1$ we need a common lower bound greater than four
for all positive penalties. Each nonpositive fitted coordinate costs at
least one unit of squared error. How many such coordinates must there be?

By the row space criterion of Schneider and Tardivel
\cite[Theorem~13(1)]{ST}, for $0<\lambda<\infty$ there is a
$z\in[-1,1]^d$ in the row space of $X$ with $z_j=1$ wherever
$\widehat b_j>0$. Indeed the optimality condition gives
$z=X^\top(y-X\widehat b)/\lambda$. Thus for any unit vector $v\in\ker X$,
\[
 \Big|\sum_jv_j\Big|=|v^\top(\mathbf 1-z)|
 \le 2\max_j|v_j|\;\#\{j:\widehat b_j\le0\}
 \le 2\max_j|v_j|\,|\widehat b-\beta|^2.
\]
Choose $v$ by projecting an independent standard Gaussian onto $\ker X$
and normalizing. By rotational invariance its marginal law is uniform on
the sphere. The ratio $|\sum_jv_j|/\max_j|v_j|$ is invariant under
rescaling, so it has law $U/M$ for $U=|\sum_jg_j|$, $M=\max_j|g_j|$
and $g\sim N(0,I_d)$. Applying Cauchy--Schwarz twice gives
\[
 R_m(\lambda)\ge \tfrac12\E(U/M)
 \ge \frac{(\E U)^2}{2\E(UM)}
 \ge \frac{2d/\pi}{2\sqrt{d\,\E M^2}}
 \ge \frac{\sqrt d}{\pi\sqrt{2\log(2d)+2}}>4,
\]
where we integrated
$\Pp(M^2>a)\le\min(1,2d e^{-a/2})$ and used $\log(8192)<10$,
$\pi<22/7$. At $\infty$ the risk is $d$.
\end{proof}

The convention at zero matters. Almost surely $X$ has full row rank,
so interpolation is possible. The same pointwise lower bound on squared
error holds for every minimum $\ell_1$ norm interpolant by the basis
pursuit part of \cite[Theorem~13(1)]{ST}. In particular the limit as $\lambda\downarrow0$ is such an
interpolant by \cite[Lemma~7]{Tib}, since the positive-penalty fit
is unique almost surely.
The convention of \cite[Example~2.26]{PKWR} would thus remove the
winning estimator at $d-2$. Whether a
strict increase is possible with full column rank at both sample sizes
remains open here.

\subsection{Arbitrarily long intervals of constant risk}

For a different obstruction, return to the signal $(b,0)$ of
Section~\ref{w03orthogonal}. Suppose we halve the first column of a
standard Gaussian design. For the same contribution to the variance
of the prediction, we now pay twice as much in the penalty on the
signal coordinate as on the null coordinate. For a sufficiently
weak signal the best we can do is to set both coordinates to zero.
This can happen well after the design has full column rank.

\begin{proposition}\label{w09flat}
Assume independent standard Gaussian errors. Let
$\Sigma=\diag(1/4,1)$ and $\beta=(b,0)$ with $b>0$.
For every $n\ge 1$ such that $\delta=\sqrt n\,b/2\le 10^{-5}$, we have
$R_n^*=b^2/4$, and only $\lambda=\infty$ attains the infimum.
\end{proposition}

\begin{proof}
The difficulty is to rule out an arbitrarily small improvement from
taking a very large finite penalty. In this regime the fit will
usually be zero, and both the possible saving on the signal coordinate
and the cost of fitting noise will be small. We will compare the two
using a single tail probability.

Write $X=(U_1/2,U_2)$ with independent standard Gaussian columns in
$U=(U_1,U_2)$. Set $W=U^\top U/n$, $w_j=W_{jj}$, $a=U^\top y/\sqrt n$
and $z=\sqrt n\,(\widehat b_1/2,\widehat b_2)^\top$. At any finite $t$
the objective in these coordinates, up to an additive constant, is
\[
 z^\top Wz/2-a^\top z+t(2|z_1|+|z_2|).
\]
Since $\|W\|\le w_1+w_2$, the optimality conditions give
\[
 |a_2|\le t+(w_1+w_2)|z|,\qquad
 |a_1|\ge 2t-(w_1+w_2)|z|\quad\text{if }z_1\ne 0.
\]
These inequalities hold even at $t=0$ and for singular $W$.

To improve on the zero fit we must have $z_1\ne0$ and $|z|$ small.
More precisely, let $E=\{z_1\ne0,\ |z|\le4\delta\}$. Averaging over the
test point and multiplying by $n$, the increase in squared prediction
error over the zero fit satisfies
\begin{equation}\label{w09loss}
 |z|^2-2\delta z_1\ \ge\ |z|^2/2-2\delta^2\mathbf 1_E.
\end{equation}
Indeed, complete the square on $E$ and use $2\delta z_1\le |z|^2/2$
off $E$. The negative part is bounded, so we may take expectations
even when the risk is infinite.

The two thresholds $t$ and $2t$ suggest comparing the scores at an
intermediate level for $t$ large. Put $m=\max(1,t)$ and, for
independent $w\sim\chi_n^2/n$ and $Z\sim N(0,1)$, set
$p=\Pp(\sqrt w\,|Z|\ge5m/4)$. Since
$y=\delta U_1/\sqrt n+\varepsilon$, conditioning on each column
separately gives
\[
 a_1\mid U_1\sim N(\delta w_1,w_1),\qquad
 a_2\mid U_2\sim N(0,(1+\delta^2/n)w_2).
\]
Thus $\Pp(|a_2|\ge5m/4)\ge p$ and
$\Pp(|a_1-\delta w_1|\ge5m/4)=p$. We need only these marginal laws.

We must take some care in discarding exceptionally long columns,
since the probability we discard must be small even compared to $p$.
For $H=\{\max(w_1,w_2)>40m\}$ the chi-square moment generating function
at $1/4$ gives $\Pp(H)\le 2^{1+n/2}e^{-10nm}$. To bound $p$ from
below, require all $n$ standard normals defining $w$ to lie in
$[\sqrt m,\sqrt m+1]$ and $Z$ to lie in $[5\sqrt m/4,5\sqrt m/4+1]$.
The minimum densities on these intervals exceed $e^{-3m}$ and
$e^{-4m}$, respectively, so $p\ge e^{-(3n+4)m}\ge e^{-7nm}$.
In particular $\Pp(H)\le p/2$.

On $H^c$ with $|a_2|\ge5m/4$, the first optimality inequality gives
$|z|\ge (m/4)/(80m)=1/320$. This event has probability at least $p/2$,
so $\E|z|^2/2\ge p/409600$. On the other hand, if $t\ge1$, the second
optimality inequality on $E\cap H^c$ gives
\[
 |a_1-\delta w_1|\ge(2-360\delta)t\ge5m/4.
\]
Thus $\Pp(E)\le3p/2$, and the expected increase in \eqref{w09loss} is
at least $p(1/409600-3\delta^2)>0$.

For $t<1$ it suffices to use $\Pp(E)\le1$, since now $m=1$ and
$p\ge e^{-5}/12$. Indeed, $\Pp(w\ge1/2)\ge1/(4\E w^2)\ge1/12$
by Cauchy--Schwarz, and $\Pp(Z\ge5\sqrt2/4)\ge e^{-5}$ by integrating
over a unit interval. Again $p/409600>2\delta^2$, proving strict
excess risk at every finite penalty.
\end{proof}

Given any positive integer $M$, we may therefore choose
$b=2\cdot10^{-5}/\sqrt M$ once and obtain the same oracle risk at
every sample size through $M$. In particular, while the bound of
Proposition~\ref{w11prop} allows individual coefficients to be
arbitrarily small, some dependence on the size of the signal as a
whole is necessary.

\begin{remark}[Fixed coordinate weights]\label{weights}

In Proposition~\ref{w09flat}, unequal feature variances gave rise
to unequal costs for fitting the two coordinates when we measured
both in units of prediction error. We can also make this change of
variables in the other direction. Suppose we assign fixed positive
weights $w_1,\ldots,w_d$ before seeing the data, and tune a single
multiplier of $\sum_jw_j|b_j|$. We keep the same prediction risk,
deterministic infimum and conventions at the endpoints.

Put $D=\diag(w_1,\ldots,w_d)$. Substituting $c=Db$ gives the
ordinary Lasso with design $XD^{-1}$, target $D\beta$ and test
covariance $D^{-1}\Sigma D^{-1}$. The prediction errors agree
pointwise since the transformed test covariate is $D^{-1}x_0$.
For $n\ge d$ the solutions are almost surely unique even at zero
penalty, so Theorem~\ref{main} applies with these transformed
parameters, as does the expansion for Gaussian errors. In particular,
the sufficient sample size of Proposition~\ref{w11prop} is unchanged,
since $(D\beta)^\top D^{-1}\Sigma D^{-1}(D\beta)=\beta^\top\Sigma\beta$.

Below full column rank, applying the least squares convention in the
new coordinates would minimize $|Db|$ among least squares solutions.
This need not minimize $|b|$, so we make no such transfer at that
endpoint.
\end{remark}

\section{The role of independence of the errors}\label{w08:noise}

Recall that, in the proof of Proposition~\ref{w05prop}, we could
condition on the errors and rotate the observations so that the
errors entered our calculation only through
\[
 V_n=\frac{|\varepsilon|^2}{n}.
\]
It is worth distinguishing two facts about this quantity. In units
where $\sigma^2=1$, the conditional moment assumptions of Dusini and
Patil~\cite[Assumption~A and (68)]{DP} imply $\E V_n=1$, while under the hypotheses of
Theorem~\ref{main} we also have $V_n\to1$ almost surely. For ridge
regression with a deterministic penalty, the coefficient error given
the design is affine in the noise, so that the conditional moments
already determine the expected prediction loss. To see why this
distinction matters for the Lasso, let us return to the example of
one nonzero coefficient.

We take $\Sigma=I$ and $\beta=b e_1$ with $b\ne0$, keeping the noise
independent of the design but allowing dependence among the errors.
Suppose that along some subsequence we can couple the $V_n$ so that
\[
   V_n\longrightarrow V\quad\text{almost surely},\qquad
   \E V=1,\qquad \sup_n\E V_n^2<\infty.
\]
For convenience write $\rho(a)=\E[(|g_1|-a)_+^2]$ for the risk
$\rho(0,a)$ of Section~\ref{w03orthogonal}, with $g_1$ standard normal.
We claim that along this subsequence
\begin{equation}\label{w08:mix}
  nR_n^*\longrightarrow
  \min_{t\ge0}\big\{1+t^2+(d-1)\E[V\rho(t/\sqrt V)]\big\},
\end{equation}
where we take the product inside the expectation to be zero when $V=0$.
Thus a sample with unusually large $V$ contributes to the risk of
each null coordinate with a large weight and with a \emph{smaller}
threshold in noise units. We could compensate by increasing $t$,
but we must use the same $t$ for all samples, paying the squared bias
$t^2$ on the first coefficient even when there is no noise at all.

To verify \eqref{w08:mix}, rotate the error vector to $|\varepsilon|e_1$
as before. Since the rotated design still has independent standard
Gaussian entries, we can realize the normalized score and Gram matrix
jointly as
\[
   x=\sqrt{V_n}\,g,\qquad
   W=\frac{1}{n}\left(gg^\top+\sum_{i=1}^{n-1}z_i z_i^\top\right),
\]
where $g,z_1,z_2,\ldots$ are independent standard Gaussian vectors
independent of the energies. In particular $W\to I$ almost surely.
For any deterministic $t_n\to t<\infty$, the scaled error
$v_n=\sqrt n(\widehat b_n(t_n\sqrt n)-\beta)$ satisfies
\[
 Wv_n=x-t_n\xi_n,\qquad
 \xi_n\in\partial\|\beta+v_n/\sqrt n\|_1,\qquad
 |v_n|\le \|W^{-1}\|(\sqrt{V_n}|g|+t_n\sqrt d).
\]
Almost surely the bound stays finite as $n$ grows, so the first
fitted coefficient eventually has the sign of $b$. For $j>1$,
$(\xi_n)_j$ is a subgradient of absolute value at $(v_n)_j$.
Passing to subsequential limits and using the closed graph of this
subgradient, we obtain the same limit for every convergent subsequence,
with entries
\[
 \sqrt V g_1-t\sign(b),\qquad
 \sign(g_j)(\sqrt V|g_j|-t)_+\quad (j>1).
\]
The displayed bound on $|v_n|$ also gives uniformly bounded fourth
moments for all large $n$, by independence of $V_n$ from $(W,g)$
and Cauchy--Schwarz with the eighth inverse moment of $W$.
Taking expectations of squared norms now gives the expression inside
the minimum in \eqref{w08:mix}.

It remains to justify optimizing this expression. Choose deterministic
penalties within $n^{-2}$ of the infimum in risk. Comparison with $t=0$
bounds their scaled risks. Thus the penalties are eventually finite,
since at infinity the scaled risk is $nb^2$, and the corresponding
$v_n$ are tight. With probability tending to one the first fitted entry
is nonzero, in which case $t_n=|(x-Wv_n)_1|$. Since the right hand
side is tight, the deterministic $t_n$ must be bounded. Along any
convergent subsequence we can therefore apply the preceding calculation
and compare with every fixed $t$, proving \eqref{w08:mix}. The limiting
curve is coercive and strictly convex by the term $t^2$ and convexity
of $\rho$.

\subsection{Alternating noise laws}

Let us first allow ourselves to choose a different joint law of the
errors at each sample size, subject to the conditional moment
requirements. Take $d=2$ and
$\varepsilon=a_n(\eta_1,\ldots,\eta_n)^\top$, where the $\eta_i$ are
independent standard normals and the scale is independent of them.
For even $n$ take $a_n=1$. For odd $n$ take $a_n=M>1$ with probability
$M^{-2}$ and zero otherwise, using a single draw for the entire sample.
Both laws have conditional mean zero and conditional covariance $I_n$
given the design, since $\E a_n^2=1$.

To compute these marginal risks, we can use the same normal sequence
at all sizes and the same scale draw at all odd sizes. The strong law
then gives $V=1$ along even sizes and $V$ equal to the squared random
scale along odd sizes. Here and in the next example the uniform bound
on $\E V_n^2$ follows by Jensen's inequality from the uniformly bounded
fourth moments of the individual errors. In the odd case the factor
$M^2$ in \eqref{w08:mix} cancels the probability $M^{-2}$, leaving
$\rho(t/M)$ for the null coordinate. Thus the even and odd limits of
$nR_n^*$ are respectively $c_1$ and $c_M$, where
\[
  c_m=\min_{t\ge0}\{1+t^2+\rho(t/m)\}.
\]
The right derivative of the objective at zero is $-2\E|g_1|/m<0$
by dominated convergence. Evaluating at the positive minimizer for
$m=M$ and using strict decrease of $\rho$ gives $c_M>c_1$. Hence
along even $n$ we have
$n(R_{n+1}^*-R_n^*)\to c_M-c_1>0$.

There is an evident objection to this example if we ask what happens
when we add an observation to a sample we already have. Even the
marginal law of the first error changes with the parity of $n$.

\subsection{Successive prefixes of one sequence}

We can in fact arrange much the same effect while keeping the law of
each individual observation fixed. The idea is to change which errors
can be nonzero \emph{simultaneously}. We will have long stretches of
observations in which the noise is spread fairly evenly over the
possible outcomes, followed by stretches in which all the errors
vanish together except on one rare event.

\begin{proposition}\label{w08:failure}
There is an infinite sequence of identically distributed observations
with independent standard Gaussian covariates, $d=16$, and $\beta=e_1$,
for which every prefix satisfies
\[
  \E[\varepsilon\mid X]=0,\qquad
  \E[\varepsilon\varepsilon^\top\mid X]=I_n,
\]
yet $R_{n+1}^*>R_n^*$ for infinitely many $n$.
The noise sequence is independent of the entire design. Its entries are
dependent and have moments of all orders.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{w08:failure}]
Suppose that nearly all of the first $n_k$ observations are of the
first kind and that we add $n_k$ of the second kind. The new observations will account for half
the expected noise energy, all on the rare event. By \eqref{w08:mix}
we can then expect to pay nearly $1/2$ on each null coordinate just
from this event, since a bounded threshold will be very small in the
corresponding noise units. We take fifteen null coordinates so that
this cost, together with the contribution from the other outcomes,
will more than double the limiting scaled risk. We need the factor
of two because we have also doubled the sample size.

More precisely, give each row $i$ a deterministic label $j_i$ in
$\{1,\ldots,m\}$. Draw a single uniform label $J$ from this set and
independent standard normals $\eta_i$, all mutually independent and
independent of the design. Put
\[
    \varepsilon_i=\sqrt m\,\mathbf 1_{\{J=j_i\}}\eta_i.
\]
Every row has the same marginal law whatever labels we choose. Each
error has variance one, and the independent normal factors give zero
means and zero cross moments even conditional on the design. Two
errors with the same label vanish on the same event almost surely.
We reserve label $m$ for the rare event $J=m$, of probability $p=1/m$.
The error in our lower bound below will be proportional to $\sqrt p$,
and for this purpose $m=2^{16}$ will suffice.

To repeat the comparison indefinitely, we need the earlier blocks to
occupy a negligible fraction of the first $n_k$ observations. Put
$n_0=0$ and $n_k=2^{2^k}$ for $k\ge1$, so $2n_{k-1}/n_k\to0$.
On $(2n_{k-1},n_k]$ cycle through labels $1,\ldots,m-1$, and on
$(n_k,2n_k]$ give every row label $m$. At $n_k$ the frequencies
of the first $m-1$ labels therefore tend to $1/(m-1)$ each, and
that of the last tends to zero. At $2n_k$ the first frequencies
are halved and the last tends to $1/2$.

Conditional on $J$, only rows with label $J$ contribute to $V_n$.
By the strong law for $\eta_i^2$ along the deterministic rows of
that label, the limit is $m$ times its limiting frequency. We obtain
\[
\begin{array}{c|cc}
 &J<m&J=m\\ \hline
 n_k &1/(1-p)&0\\
 2n_k &1/[2(1-p)]&1/(2p).
\end{array}
\]
Each limit has expectation one. By \eqref{w08:mix} the corresponding
limits of $nR_n^*$ are
\begin{align*}
 C_p&=\min_{t\ge0}\{1+t^2+15\rho(\sqrt{1-p}\,t)\},\\
 D_p&=\min_{t\ge0}\left\{1+t^2+\tfrac{15}{2}
  \big[\rho(\sqrt{2(1-p)}\,t)+\rho(\sqrt{2p}\,t)\big]\right\}.
\end{align*}

To see how much the oracle can save on the rare event, let $t$ attain
the second minimum. Comparison with zero gives $t\le4$. Since
$(r-a)_+^2\ge r^2-2ar$ for $r,a\ge0$ and $\E|g_1|\le1$, we have
$\rho(a)\ge1-2a$. Thus the last summand contributes at least
$15/2-60\sqrt{2p}$. The remaining terms are half the first objective
evaluated at $\sqrt2\,t$, plus $1/2$. Consequently
\[
 D_p\ge \tfrac12(C_p+16)-60\sqrt{2p}.
\]
On the other hand, $(r-1)_+\le r^2/4$ gives $\rho(1)\le3/16$
by the fourth moment of a standard normal. Testing $t=1/\sqrt{1-p}$
therefore gives $C_p\le1+1/(1-p)+45/16<5$.
Since $120\sqrt{2p}<1$, we have $3C_p+120\sqrt{2p}<16$ and hence
$D_p>2C_p$. It follows that
\[
 n_k(R_{2n_k}^*-R_{n_k}^*)\longrightarrow D_p/2-C_p>0 .
\]
Every sufficiently late interval $[n_k,2n_k]$ must then contain a
strict increase between successive integers.
\end{proof}

In particular, requiring consistency of the laws at all sample sizes
does not suffice to recover the conclusion of Theorem~\ref{main}.
The dependence among the errors is essential to this example.

\section{Estimating the penalty from the training sample}\label{plugin}

In the preceding examples the same penalty had to serve for samples
with quite different amounts of noise. Let us now return to independent
Gaussian errors, but allow ourselves to use the observations in
choosing the penalty. How much of the information entering our
formula for $t_*$ can we hope to recover from a single sample?
An appealing feature of the formula is how little we need to know
about $\beta$. For instance, in the two examples we started with, it
suffices to distinguish $(b,b)$ from $(b,0)$, however poorly we might
be able to estimate $b$. More generally, given $\Sigma$ and $\sigma$,
we need only the support of $\beta$ and the signs on this support.
We will estimate all of these quantities from the same observations
on which we fit the Lasso, and ask how much of the advantage of an
extra observation we retain by doing so.

For $G\succ0$, a nonempty
$B\subseteq\{1,\ldots,d\}$ and $\xi\in\{-1,1\}^B$, let
$\tau(G,B,\xi)$ be the unique minimizer from
Proposition~\ref{w04:cost} for noise variance one, support $B$ and
signs $\xi$, using $G$ as the covariance in both the local objective
and the prediction loss of Section~\ref{model}. Minimizing a Gaussian
distance given the structure of the signal also appears in
\cite[Lemma~2.2]{TPH}, in a different asymptotic regime.

To estimate the signed support, we start with least squares. For
$n>d$ and $G=X^\top X/n$ invertible put
\[
 b^0=\widehat b_n(0),\qquad
 V=\frac{|y-Xb^0|^2}{n-d},\qquad
 \widehat S=\{j:|b^0_j|> n^{-1/4}\sqrt{V(G^{-1})_{jj}}\}.
\]
We call this preliminary estimate of the support the pilot. It uses the hard threshold of \cite[Section~2 and Proposition~10]{PS} with threshold
sequence $n^{-1/4}$. The cutoff goes to zero in coefficient units
but amounts to $n^{1/4}$ estimated standard errors, so that, for
a fixed signal, it will eventually distinguish the nonzero
coefficients from the zeros with high probability. For
$\widehat S\ne\varnothing$ and $V>0$, we choose
\[
 \widehat\lambda_n=\sqrt{nV}\,
 \tau(G,\widehat S,\sign(b^0_{\widehat S})).
\]
In all other cases, including an empty pilot, $V=0$ or an undefined
prescription, set $\widehat\lambda_n=\infty$ and use the zero estimator.
We use the diagonal entries of $G^{-1}$ in the preliminary test only.
In particular, even if this test omits a variable, we still fit the
Lasso on \emph{all} the original columns.

\begin{proposition}\label{plugin:prop}
For the fixed Gaussian model with $\beta\ne0$, write
$\mathcal R_n=\E|\Sigma^{1/2}(\widehat b_n(\widehat\lambda_n)-\beta)|^2$,
with the convention just given. For a constant $B_0$ depending on the model,
\[
 \mathcal R_n=\frac Cn+\frac{B_0}{n^2}+O(n^{-3}),\qquad
 \mathcal R_n-\mathcal R_{n+1}=\frac C{n^2}+O(n^{-3}).
\]
\end{proposition}

We thus recover the entire leading gain. To see why this might be
possible despite using the responses twice, consider the three
pieces of information entering $\widehat\lambda_n$. Given the design,
the residual variance is independent of the score
$z=X^\top\varepsilon/\sqrt n$. The signed support estimate, on the
other hand, is itself a function of the score and the residual
variance. Even conditioning on the event that this estimate is
correct would in general change the law of $z$. We will first
bound the cost of replacing the estimate by the true signed support
in the risk, after which we can dispense with this conditioning.

\begin{proof}
Write $\xi_0=\sign(\beta_S)$ and let
$T(G,v)=\sqrt v\,\tau(G,S,\xi_0)$. Scaling the unit Gaussian score
and local minimizer by $\sigma$ gives $T(\Sigma,\sigma^2)=t_*$.
For full support $T$ is identically zero. Otherwise the minimum is
interior by Proposition~\ref{w04:cost}. The local integral in
Section~\ref{w06faces}, with variance one and loss $w^\top G w$,
is smooth jointly in $G,t$ near every positive definite $G$ and
positive $t$, since the extra $G$ in the loss contributes only
polynomial factors to the integrable bound following \eqref{w06box}.
The curvature bound in Proposition~\ref{w04:cost} thus gives a
strictly positive second derivative at the minimum. Applying the
implicit function theorem to the first derivative and using
uniqueness, we find that $T$ is smooth for $G\succ0$, $v>0$.
The same argument for every nonempty signed support gives
measurability of the rule.

Fix a sufficiently small closed product neighborhood $K$ of
$(\Sigma,\sigma^2)$ in this domain. Given $X$, the projections of
the Gaussian errors onto the column space of $X$ and its orthogonal
complement are independent. Thus $(n-d)V/\sigma^2$ has the
$\chi^2_{n-d}$ law independently of $X$ and $z$, since this conditional
law does not depend on $X$. By the Gram and chi-square tail bounds,
$\Pp((G,V)\notin K)=O(e^{-cn})$. On $K$ the cutoffs in the preliminary
test lie between two positive constants times $n^{-1/4}$. Every fixed
nonzero magnitude eventually exceeds twice the larger cutoff. Since
$b^0-\beta\mid X\sim N(0,\sigma^2G^{-1}/n)$, Gaussian tails bound
the probability of any error in the support or signs on $K$ by
$O(e^{-c'\sqrt n})$.

We may now replace $\widehat\lambda_n/\sqrt n$ by $T(G,V)$ on $K$
and discard $K^c$. Indeed, as in Section~\ref{prelim}, least squares
optimality gives $\|\widehat b_n(\lambda)\|_1\le\|b^0\|_1$
simultaneously for all penalties, including infinity. Thus both
scaled losses are bounded by $n\|\Sigma\|(\|b^0\|_1+|\beta|)^2$,
whose second moment is $O(n^2)$ by the inverse Gram estimates.
By Cauchy--Schwarz the two changes together cost less than any
inverse power of $n$.

It remains to condition on $X,V$ alone, given which the score has
law $N(0,\sigma^2G)$. As $T$ is bounded on $K$, the estimate for
$J_a-J$ in Section~\ref{w06faces} gives
\[
 n\mathcal R_n=\E[\mathbf1_{\{(G,V)\in K\}}L(G,V)]+O(n^{-2}),
 \qquad L(G,v)=J(G,T(G,v)).
\]
Notice that $J$ measures prediction error with the true test
covariance $\Sigma$ and uses the true noise variance $\sigma^2$.
It is only in choosing the penalty that we use $G,V$ in their place.

Expand $L$ through degree three at $(\Sigma,\sigma^2)$ on $K$.
The increments in $G,V$ are independent centered averages of $n$
copies of $Y$ from \eqref{w06H} and $n-d$ copies of $\sigma^2(g^2-1)$
for $g\sim N(0,1)$, respectively. Their fourth moments are
$O(n^{-2})$, giving the same bound on the expected remainder.
Restoring the complement in the Taylor polynomial costs exponentially
little by the moment bounds. The linear and mixed quadratic terms
vanish in expectation, and the cubic terms are $O(n^{-2})$ by
centering. Since $\mathrm{Var}(V)=2\sigma^4/(n-d)$, we obtain the
asserted expansion with
\[
 B_0=\tfrac12\E D_G^2 L[Y,Y]+\sigma^4\partial_v^2 L,
\]
where all derivatives are evaluated at $(\Sigma,\sigma^2)$.
Subtracting the expansions at successive sizes proves the second
assertion.
\end{proof}

There are two qualifications to this agreement with the oracle.
The coefficient $B_0$ may differ from $H(t_*)$, and in estimating
the signs we used that the nonzero coefficients are fixed. We
consider the effects of these two qualifications in turn.

\subsection{The effect of estimating the covariance}\label{plugin:second}

How much do we pay for estimating $t_*$? Since the first-order risks
agree, the first place we might see a cost is at order $n^{-2}$,
precisely the order of the gain from one observation. Somewhat
surprisingly, even the sign of this cost depends on which parameters
we estimate.

Return to $\Sigma=I_2$, $\beta=(1,0)$ and $\sigma=1$, and put
$z=t_*$, $p=2\overline\Phi(z)$ and $C=1+p$. Suppose we are given
$\Sigma$ and use it in place of $G$ in $\tau$, keeping the same
estimates of the signs, support and residual variance. Denote the
risk of this rule by $\mathcal R_n^{\rm known}$. We claim that
\begin{align*}
 \lim_{n\to\infty} n^2(\mathcal R_n^{\rm known}-R_n^*)&=Cz^2/2>0,\\
 \lim_{n\to\infty} n^2(\mathcal R_n-R_n^*)&=-4z^2(2-p)/C<0 .
\end{align*}
Thus, by using the empirical covariance even when we know the true
one, we can improve on the best deterministic choice of penalty.
For a discussion of this possibility in the context of Stein's unbiased risk estimate (SURE), see
Tibshirani and Rosset~\cite[Remark~2]{TR}.

To understand how this is possible, recall that the oracle must use
the same penalty on every design of a given size. Though the slope
of the limiting risk vanishes at $z$, the slope of the risk
conditional on the design can have either sign. On a design where
this slope is negative, for instance, we would like to increase the
penalty a little. Estimating the noise variance introduces a
fluctuation independent of the design, for which we pay a price
proportional to the curvature. Using the empirical covariance as
well allows the penalty to fluctuate in the direction favorable
to us. We will see that the resulting covariance term more than
pays for both fluctuations.

\begin{proof}
Let $P(G,t)$ be the local risk used for tuning at unit noise variance
and with the true signed support. It uses $G$ for the test covariance,
whereas $J(G,t)$ uses $I_2$. Put $q(t)=\E(|g|-t)_+^2$ for
$g\sim N(0,1)$. At $G=I_2$ both risks reduce to $1+t^2+q(t)$,
so by Section~\ref{w03orthogonal}, $q'(z)=-2z$, $q''(z)=2p$
and $P_{tt}(I_2,z)=J_{tt}(I_2,z)=2C$.

Write $Y=xx^\top-I_2$ for $x\sim N(0,I_2)$. The two first variations
of interest in Proposition~\ref{plugin:prop} are
\[
 u=D_GT[Y],\qquad m=D_GJ_t[Y],
\]
the changes in the scaled penalty and in the slope of the risk,
respectively. We evaluate $T$ at $(I_2,1)$ and $J,P$ at $(I_2,z)$.
By the chain rule and \eqref{w06H},
\[
 B_0-H(z)=\E[mu]+C\E[u^2]+2C(T_v)^2,\qquad T_v=z/2 .
\]
Indeed, $D_G^2J$ gives $H(z)$ after averaging and dividing by two,
and the second derivatives of $T$ are all multiplied by $J_t=0$.
Mixed design and variance terms vanish by independence and centering.
For the known-covariance rule the same expansion applies with
$T(G,v)=\sqrt v\,z$ on the true signed support. Thus $u=0$ and
only the last term remains, proving our first claim.

For the empirical rule, differentiating $P_t(G,T(G,1))=0$ gives
$u=-D_GP_t[Y]/(2C)$. It suffices to calculate the two risks for
diagonal $G$. Indeed, reflecting the second coordinate of both the
score and the fit preserves the local penalty and changes the sign
of the off-diagonal entry of $G$. Both $J$ and $P$ are therefore
even in this entry, so it contributes nothing to $m$ or $u$ at $I_2$.

For $G=\diag(a,b)$ the two errors are $(\sqrt a\,g_1-t)/a$ and
$\eta_{t/\sqrt b}(g_2)/\sqrt b$ for independent standard normals.
Measuring them with the two test covariances gives
\begin{align*}
 J(G,t)&=a^{-1}+t^2a^{-2}+b^{-1}q(t/\sqrt b),\\
 P(G,t)&=1+t^2a^{-1}+q(t/\sqrt b).
\end{align*}
Differentiating at $(a,b,t)=(1,1,z)$ yields
\[
 (J_{at},J_{bt})=z(-4,3-p),\qquad
 (P_{at},P_{bt})=z(-2,1-p).
\]
Hence $m=z[-4Y_{11}+(3-p)Y_{22}]$ and
$u=z[2Y_{11}+(p-1)Y_{22}]/(2C)$. In particular, a fluctuation of
either diagonal entry alone moves the penalty and the slope in
opposite directions. Since the diagonal entries of $Y$ are
independent, centered and of variance two,
\[
 B_0-H(z)=\frac{z^2}{C}\left[
 -8+(3-p)(p-1)+\frac{4+(p-1)^2}{2}+\frac{C^2}{2}\right]
 =-\frac{4z^2(2-p)}{C}.
\]
Thus the negative mixed term $\E[mu]$ outweighs both curvature costs.
\end{proof}

\subsection{Small coefficients and the preliminary test}\label{pilotbd}

The sample size bound for the deterministic oracle in
Proposition~\ref{w11prop} depends on $\beta$ only through its total
signal variance. Could we hope for a similar bound for our rule?
Recall that the preliminary test declares a coefficient present
once its least squares estimate exceeds $n^{1/4}$ estimated standard
errors in absolute value. A coefficient near this cutoff can be
large enough that the Lasso almost always retains it, even while
the preliminary test frequently omits it. Such an omission still has
a consequence for the fit, since it changes the penalty we apply
to \emph{every} coefficient.

\begin{proposition}\label{pilotfailure}
Take $\sigma=1$, $\Sigma=I_2$ and independent Gaussian errors.
There is an absolute $c>0$ such that for every sufficiently large $n$
we can choose a \emph{single} unit vector $\beta$ for the interval
$[n,m]$, $m=n+\lfloor 4n^{3/4}\rfloor$, for which
\[
 \mathcal R_{j+1}(\beta)-\mathcal R_j(\beta)\ge c j^{-7/4}
 \quad\text{for some } n\le j<m .
\]
The deterministic oracle improves at every step of this interval.
\end{proposition}

\begin{proof}
We will arrange that, between the two endpoints, the preliminary
cutoff moves from two standard errors above the second coefficient
to just one above it. This will change the probability of choosing
a positive penalty by an appreciable amount, even though the sample
size changes by a vanishing fraction.

Set $\theta=n^{-1/4}-2n^{-1/2}$ and
$\beta=(\sqrt{1-\theta^2},\theta)$. For $k=n,m$ put
$h_k=k^{1/4}-\sqrt k\,\theta$. Then
\[
 h_n=2,\qquad h_m\to1,
\]
since $m^{1/4}=n^{1/4}+1+o(1)$ and $\sqrt m\,\theta=n^{1/4}+o(1)$.
In particular $\sqrt k\,\theta$ diverges at both endpoints.

To relate $h_k$ to the actual cutoff, write
$g=G^{1/2}\sqrt k(b^0-\beta)$, a standard normal vector independent
of $G,V$. Both $G-I_2$ and $V-1$ are $O_{\Pp}(k^{-1/2})$ by their
second moments. In noise units the random cutoff is therefore
$k^{1/4}\sqrt{V(G^{-1})_{22}}=k^{1/4}+o_{\Pp}(1)$ and the second
least squares coefficient is $\sqrt k\,\theta+g_2+o_{\Pp}(1)$.
Along either endpoint sequence let $h$ be the limit of $h_k$.
By continuity of the Gaussian law, the event that the preliminary
test omits coordinate two differs from $\{g_2\le h\}$ by an event
of vanishing probability. The resulting omission probability
$\Phi(h)+o(1)$ is familiar from the fixed-design analysis of
\cite[Theorem~11(b2), case~3]{PS}. We need the event itself,
since we will use $g_2$ a second time in the fit.
The first coordinate passes the test with
positive sign with probability tending to one.

Write $z_0$ for the threshold at a true zero in
Corollary~\ref{w03:crossover}. If both coordinates pass, the pilot
chooses zero penalty. Otherwise, provided the first coordinate
passes with positive sign, the pilot uses the sparse pattern. Thus
by continuity of the tuning function,
\[
 \widehat\lambda_k/\sqrt k
   =z_0\mathbf1_{\{g_2\le h\}}+o_{\Pp}(1),
\]
where we may disregard an empty pilot for convergence in probability.
Now both coordinates in the \emph{final} fit are positive with
probability tending to one. Indeed, for
$u=\sqrt k(\widehat b_k(\widehat\lambda_k)-\beta)$ we have at finite
penalties
\[
 u=G^{-1/2}g-(\widehat\lambda_k/\sqrt k)G^{-1}\eta,\qquad
 |\eta|\le\sqrt2 .
\]
Thus $u=O_{\Pp}(1)$, while both true coefficients diverge in noise
units. Substituting their signs gives
\[
 u=g-z_0\mathbf1_{\{g_2\le h\}}(1,1)^\top+o_{\Pp}(1).
\]

This formula suggests why the risk can increase as $h$ decreases
from two to one. Couple the two limiting experiments using the
same $g$. We cease to shrink on those samples where the
second least squares estimate overshoots its target by between one
and two noise units. On each of these samples the shift by $z_0$ would have
brought the second estimate closer to its target. Replacing the preliminary decision
by an independent draw with the right probability would lose this
effect, since it matters that the same $g_2$ occurs twice.

To pass to expectations, restrict $(G,V)$ to a small compact
neighborhood of $(I_2,1)$ and require that the first coefficient
pass the test with positive sign. The exceptional probability is
exponentially small by the argument of Proposition~\ref{plugin:prop},
since $\beta_1\ge1/2$ eventually. On this event of high probability
the finitely many continuous tuning functions are bounded, giving
$|u|\le C'(1+|g|)$. Globally the least squares bound in that proof
gives $\E|u|^4=O(k^2)$ uniformly over these unit signals, so
Cauchy--Schwarz controls the exceptions.

Using $\E[g_2\mathbf1_{\{g_2\le h\}}]=-\phi(h)$ and writing
$\Phi=1-\overline\Phi$, we obtain
\[
 k\mathcal R_k(\beta)\longrightarrow
 D(h)=2+2z_0^2\Phi(h)+2z_0\phi(h).
\]
As $h$ decreases, we incur the squared shift $2z_0^2$ less often, but
the increase in the last term more than offsets this saving. Indeed,
$D'(h)=2z_0\phi(h)(z_0-h)<0$ on $[1,2]$. Since $m/n\to1$,
$n(\mathcal R_m-\mathcal R_n)\to D(1)-D(2)>0$.
Averaging the increments over at most $4n^{3/4}$ steps proves
the claim with $c=(D(1)-D(2))/8$. The final assertion follows from
Proposition~\ref{w11prop} since the signal variance is one.
\end{proof}

The increases can occur arbitrarily late because we change the model
\emph{between} intervals. For any one fixed model the eventual
decrease of Proposition~\ref{plugin:prop} still holds.

Finally, what becomes of the saving over the deterministic oracle
in Section~\ref{plugin:second} if we change a zero coefficient by
just one standard error? More generally take $\beta=(1,a/\sqrt n)$
as in Corollary~\ref{w03:crossover}. At this smaller scale the second
least squares coefficient in noise units is tight, while the cutoff
diverges. Thus the pilot chooses the sparse pattern with probability
tending to one and the scaled penalty converges to $z_0$, whatever
the fixed value of $a$. The same bounds as above apply to this
bounded sequence of signals. Coupling with a common $g$, the compact
convergence of the centered objectives in Proposition~\ref{w05prop}
gives limiting error $(g_1-z_0,\eta_{z_0}(a+g_2)-a)$. Consequently
\[
 n(\mathcal R_n-R_n^*)\longrightarrow L_a(z_0)-L_a(z_a)>0
 \qquad(a>0),
\]
by strict decrease of $z_a$ and uniqueness of the optimum.
The pilot still chooses the penalty appropriate for an exact zero,
whereas the oracle already prefers a smaller one. The saving of order
$n^{-2}$ at zero has become a loss of order $n^{-1}$.

\section{Numerical comparisons of the one-step gain}\label{bench}

\subsection{Two fixed signals}

Let us return to the two signals $(1,1)$ and $(1,0)$ of
Section~\ref{w03orthogonal}, this time with Gaussian rows,
$\Sigma=I_2$ and independent standard Gaussian errors. We would
like to see how well $2/n^2$ and $1.663/n^2$, respectively,
approximate the gain from one more observation. Here we can use
our knowledge of the population to simulate many training samples
and choose a single penalty for all of them. This is our way of
approximating the deterministic oracle, quite a different task from
choosing a penalty from one sample as in Section~\ref{plugin}.

Even if we knew the optimal penalties, we would have to subtract
two risks of order $1/n$ to estimate a difference of order $1/n^2$. As in the proof of
Proposition~\ref{w05prop}, we can take advantage of the freedom
to couple the two experiments. Here we condition on the designs.
We share the first $n$ rows and, writing $L_k$ for the lower
Cholesky factor of $X^\top X/k$ at size $k$, use $L_n g$ and
$L_{n+1}g$ for the two normalized scores, with the \emph{same}
standard Gaussian vector $g$ independent of the designs. This gives
each score its correct conditional law and lets us estimate the
gain by averaging paired differences. We integrate out the test
point exactly. For the paired comparison and the distinction
between tuning and evaluation error, we follow
Dusini and Patil~\cite[Section~5.1 and Appendix~D.2]{DP}.

In all three experiments there is a further source of error. If
$\widetilde\lambda_k$ is the penalty we chose by simulation at size
$k$, write $e_k=R_k(\widetilde\lambda_k)-R_k^*$. Using independent samples for evaluation, we find that conditional
on these choices the expected difference of the two evaluation losses
is
\[
 (R_n^*-R_{n+1}^*)+(e_n-e_{n+1}).
\]
A larger evaluation sample lets us estimate this sum more precisely,
but cannot tell us how much of it is due to the second term. Although
each $e_k$ is nonnegative, their difference can have either sign.

At each size we minimized the average scaled prediction loss over
$131{,}072$ independent simulated fits on the grid
$t=0,2^{-14},\ldots,2$. Holding these choices fixed, we evaluated
the gain on $262{,}144$ fresh pairs. For instance, at $n=1024$ the
two estimates in Figure~\ref{plot} are $2.021$ and $1.673$, each
with standard error $0.009$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{paired-gains.pdf}
\caption{Estimated gain multiplied by $n^2$ for the two signals.
The horizontal lines give the limiting constants. The bars extend
$1.96$ estimated standard errors in each direction, conditional
on the penalties chosen in the tuning experiment.}
\label{plot}
\end{figure}

How much do we lose by searching over a grid? On the same tuning
samples we also minimized the entire piecewise quadratic curve.
The largest excess we observed from using the grid was less than
$1.6\cdot10^{-9}$ in scaled risk units. This comparison leaves open
how well we estimated the curve itself. Indeed, minimizing the
population risk on a grid gives an upper bound on its infimum,
while minimizing a simulated average on that grid need not do so.
Neither this check nor the error bars in Figure~\ref{plot}
certify the sign of an oracle gain.

\subsection{A coefficient one standard error from zero}\label{localstudy}

For the two signals above, the scaled risk, the expected number of
selected coordinates and the scaled gain all have the same limit
at optimal tuning. For the count this follows from the eventual
agreement of supports in the proof of Proposition~\ref{w05prop}
and bounded convergence. Corollary~\ref{w03:crossover} gives us a way to
separate all three. Take $b=a=\sigma=1$ there, again with independent
Gaussian errors. We use $\beta=(1,1/\sqrt n)$ at \emph{both} sample
sizes in each row of Table~\ref{tab:local}, so the population changes
only when we pass from one row to another. Whenever we miss the
second coefficient at size $n$, it contributes exactly one unit to
the scaled loss. We should therefore see a gap between the scaled
risk and gain approaching the probability of this omission. The
limiting count lies between the two, quite close to the risk.

We chose the penalties separately on $524{,}288$ pairs and evaluated
them on $4{,}194{,}304$ fresh pairs, coupled as before. Here and in
the next example we minimized the simulated risk along the entire
path. Indeed, between successive changes of signed support the fit
is affine in $t$ (see \cite[eq.~(15) and Lemma~6]{Tib}), so its
loss is quadratic. By sorting the breakpoints
of all the fits together, we need only update three coefficients of
the average loss as we pass each breakpoint. We checked the minimum
on every interval, including the final constant piece, allowing a
variable which left the fit to reenter.

\begin{table}[htbp]
\centering
\caption{One standard error from zero. The first three estimates
give $n$ times the risk, the mean number of nonzero fitted
coefficients at size $n$, and $n^2$ times the gain. For comparison
we also estimated the scaled gain using the limiting threshold $z_1$
at both sizes on the same evaluation draws. Parentheses give one
standard error in the last displayed digits, conditional on tuning.
The last row gives the Gaussian limits from
Corollary~\ref{w03:crossover}.}
\label{tab:local}
\smallskip
\begin{tabular}{@{}rcccc@{}}
\toprule
$n$ & Scaled risk & Count & Scaled gain & Gain at $z_1$, scaled\\
\midrule
64   &1.95860(98)&1.86998(16)&1.8839(23)&1.8832(23)\\
256  &1.89678(92)&1.87365(16)&1.7826(21)&1.7824(21)\\
1024 &1.88311(91)&1.87489(16)&1.7602(21)&1.7606(21)\\
4096 &1.87848(91)&1.87498(16)&1.7547(21)&1.7548(21)\\
\midrule
Limit &1.87789&1.87516&1.7531&1.7531\\
\bottomrule
\end{tabular}
\end{table}

At $n=4096$ the estimated difference between scaled risk and gain is
about $0.124$, whereas subtracting the count from the scaled risk gives
only $0.00350$ with standard error $0.00093$. It would have been
difficult to anticipate even the ordering of the three limits from
the first row of the table. At $n=64$ the estimated gain exceeds the
count, and we see much the same gain if we use $z_1$ at both sizes.

\subsection{The effect of signs with correlated features}\label{arstudy}

In the example at the end of Section~\ref{w04:geometry}, taking the
two nonzero coefficients to have the same sign increased $C$. Recall
that the corresponding features were uncorrelated, so that the signs
could only affect the cost of fitting the null coordinate. We will
see that if the two features are themselves correlated, we can
reverse this comparison.

Take $d=4$, $\Sigma_{ij}=r^{|i-j|}$ with $r=4/5$, and independent
standard Gaussian errors. We consider the three directions
\[
 (1,1,1,1),\qquad (1,0,1,0),\qquad (1,0,-1,0),
\]
dividing each vector $v$ by $\sqrt{v^\top\Sigma v}$ so that the
signal variance is one in all three cases. In particular the two
sparse signals have the same support but different magnitudes.
These magnitudes will matter in the simulations, though they do
not enter the calculation of $C$.

For the sparse signals write $S=(1,3)$, $J=(2,4)$ and
$a=(1,e)^\top$ with $e=\pm1$. It is convenient to regress the
features in $J$ on those in $S$, since the two residuals are
uncorrelated. Indeed, the regression coefficients
$B=\Sigma_{JS}\Sigma_{SS}^{-1}$ and residual covariance
$D=\Sigma_{JJ}-B\Sigma_{SJ}$ are
\[
 B=\begin{pmatrix}20/41&20/41\\0&4/5\end{pmatrix},
 \qquad D=\diag(9/41,9/25).
\]
Huang's reduction~\cite[eqs.~(16)--(17) and (50)]{Huang} now gives
two independent problems. Indeed the score after eliminating $S$ is
$Z_J-BZ_S+tBa$, independent of $Z_S$ and of covariance $D$.
In the loss, the part on the signal span is
$w^\top\Sigma_{SS}w$ with
$w=u_S+B^\top u_J=\Sigma_{SS}^{-1}(Z_S-ta)$, and the remaining
part is $u_J^\top D u_J$. Since $D$
is diagonal, we need only soft-threshold each entry at $t$ and
divide by the corresponding diagonal entry.

For $g$ standard normal write
$T(x)=\E(g-x)_+^2=(1+x^2)\overline\Phi(x)-x\phi(x)$.
Splitting the two tails of each thresholded coordinate gives
\[
 F_e(t)=2+\frac{2t^2}{1+er^2}
 +\sum_{j\in J}\sum_{\delta=\pm1}
 T\left(t\frac{1+\delta(Ba)_j}{\sqrt{D_{jj}}}\right),
\]
where we index the rows of $B,D$ by $2,4$. Thus taking like signs
still shifts the score at coordinate two further from zero, but
now it also reduces the cost of shrinking the two signal coordinates.
Coordinate four contributes the same amount in either case.

To see which effect is larger, fix $t>0$ and put $x=t/\sqrt{D_{22}}$
and $h=(40/41)x$. The second coordinate contributes $2T(x)$ for
opposite signs and $T(x-h)+T(x+h)$ for like signs. Since $x-h>0$,
we have $T''(y)=2\overline\Phi(y)<1$ throughout $[x-h,x+h]$, giving
\[
 T(x-h)+T(x+h)-2T(x)<h^2
 =\left(\frac{2}{1-r^2}-\frac{2}{1+r^2}\right)t^2 .
\]
The expression on the right is precisely what we save on the
signal coordinates. Thus $F_+(t)<F_-(t)$ for every $t>0$, and
evaluating at the positive minimizer for opposite signs gives the
same strict ordering after tuning. Solving the one-dimensional
stationary equations gives $(t_*,C)$ approximately $(0.368,3.139)$
for like signs and $(0.243,3.305)$ for opposite signs. For the
dense signal the pair is $(0,4)$.

As in \cite[Figure~1 and Section~5]{DP}, we would like to know
whether the limiting formulas for the penalty and the gain become
accurate at about the same sample size. In Figure~\ref{fig:ar}
we also show the scaled risk, which has the same limit as the
scaled gain. We used the path calculation of Section~\ref{localstudy}
with $32{,}768$ pairs for tuning and $98{,}304$ fresh pairs for
evaluation. To check this calculation we separately enumerated
all $3^4$ signed supports for $21{,}504$ fits at seven penalties
and four sizes. The two computations of the scaled loss differed
by less than $1.6\cdot10^{-12}$ in every case.

\begin{figure}[!htbp]
\centering
\includegraphics[width=.88\linewidth]{figures/correlated.pdf}
\caption{Three signals of equal variance, with separate tuning at
each sample size. From top to bottom we show the selected $t$,
the estimated $nR_n$ and the estimated $n^2$ times the gain.
Dashed lines give $t_*$, $C$ and $C$, respectively. Vertical bars
on the lower two panels extend $1.96$ conditional Monte Carlo
standard errors in each direction. Many fit inside the symbols.}
\label{fig:ar}
\end{figure}

Consider the first point for opposite signs. Already at $n=12$ we
selected $t=0.241$, close to the limiting $0.243$, yet our estimate
of the scaled gain was $4.717$ (standard error $0.037$), about $43\%$
above $C$. In the dense case we see a different discrepancy. At
$n=192$ the estimated scaled risk was $3.998$ (standard error
$0.009$), close to $4$, while the selected $t$ was still $0.147$.
Thus even very good agreement in one panel can be a poor guide to
what we should expect in another.

\section{Further questions}

In Proposition~\ref{w09jump} the penalty that wins at the smaller
sample size is zero, and replacing the fit there by the limit of the
fits at positive penalties would invalidate our argument. This
distinction disappears once $n\ge d$. Thus we would be particularly
interested to know whether, in the Gaussian model, we always have
$R_{n+1}^*\le R_n^*$ for $n\ge d$. We have to allow equality here,
since the constant stretches in Proposition~\ref{w09flat} can extend
arbitrarily far beyond $d$. For strict improvement, how far can we
reduce the sufficient sample size in Proposition~\ref{w11prop} while
retaining its dependence on $\beta$ only through the total signal
variance?

For the rule of Section~\ref{plugin}, the difficulty in
Proposition~\ref{pilotfailure} arises when a coefficient is large
enough for the Lasso to select it quite reliably, but small enough
that the preliminary test frequently misses it. Can we make the
penalty vary more smoothly with the estimated coefficient so as to
avoid these increases while retaining the same leading gain at each
fixed nonzero signal?

We would also like to understand the effect of choosing the penalty
by cross-validation, along the lines of the analysis of generalized
cross-validation for ridge in \cite[Theorem~E.2]{DP}.
For the Lasso, Adusumilli, Kasy and Wilson~\cite[Theorem~1 and
Corollary~1]{AKW} study leave-one-out cross-validation in a local
model where the whole coefficient vector is of order $n^{-1/2}$.
Their grid is finite and fixed in local units (corresponding to
$t$, up to normalization). Under their regularity assumptions they
obtain a limiting loss distribution and convergence of truncated
risks by comparison with SURE in a Gaussian experiment. As in the
calculation at the screening threshold, the same noise enters both
the choice of penalty and the error of the fit. Thus even knowing
the law of the penalty would not justify averaging the fixed-penalty
risks against this law. Can we control this dependence well enough
to compare consecutive sample sizes for a specified cross-validation
rule for the Lasso?

\par\bigskip\phantomsection\addcontentsline{toc}{section}{References}
{\small\raggedright
}
\clearpage
\appendix
\section{Orchestrator's notes}\label{w10notes}
AI agents wrote these notes from the project's dated records. Their
organization follows the title note and Appendix~A of
\href{https://hexagonmath.org/pdf/2612.03978v1}{the Paley graph
manuscript, hexagon:2612.03978v1}.

\subsection{Human guidance provided}
On December 30, 2026, Debsurya De asked what happens to the best
expected prediction risk if we replace ridge regression in Dusini and
Patil's theorem by the Lasso. He selected the reference, set the
100-page limit, and asked for an account of the human guidance behind
the work. His instructions also called for separate proof attempts,
adversarial review, numerical checks and a Lean formalization.

ChatGPT prepared the brief that De supplied. The comparison of
$(b,b)$ with $(b,0)$, the proposed scale $\sqrt n$, the plan to
integrate over faces of the optimality conditions and the suggestion
to couple consecutive sample sizes came from that brief. ChatGPT
also proposed the test with alternating noise laws.

After the first, 28-page draft, De asked for diagrams and numerical
studies. He then asked the agents to discuss which additions would
improve the paper and to exercise their judgment in selecting them.
After the illustrated, 40-page draft, he asked for a revision of
the mathematical exposition throughout, with independent assessments
by the writers and proofreaders. He specified his two papers with
Dmitriy Kunisky as the primary writing samples. The agents treated
them as examples of joint writing.
After the 51-page version De asked for a review of mathematical
attribution, identified ten papers to check and asked that existing
proofs be used wherever their hypotheses matched. The record documents problem
selection and editorial direction by De. It contains no evidence of
a proof supplied by De, personal drafting or editing of the text,
or human verification of the arguments.

\subsection{Resources used}
\begin{center}
\normalsize
\begin{tabular}{@{}p{.32\linewidth}p{.59\linewidth}@{}}
\toprule
Item & Recorded use\\
\midrule
Planning & ChatGPT, exact model identifier unavailable\\
Research and writing & OpenAI Codex, GPT-6 family, one lead\\
Distinct subagents & 200 distinct workers excluding the lead, each with a written return\\
Observed concurrency & 27 simultaneously running subagents observed\\
Human guidance & Initial brief and four editorial requests\\
Research & Initial derivations, then reconstruction and challenge\\
Formalization & Two cycles using Lean 4.24.0 and pinned Mathlib\\
Internal review & 32 AI reviewers and eight separate AI readers. Thirteen result packets in the first draft, 18 in the illustrated and subsequent drafts.\\
\bottomrule
\end{tabular}
\end{center}
Agents could receive several assignments. A roster snapshot only gives
a lower bound on the true peak. Research, drafting and formalization
overlapped. No reliable measure of aggregate compute was available.
The AI reviewers shared a model family and project materials, so their
reports may share errors. The project has no documented external peer
review.

\subsection{Chronology of progress}
The following checkpoints all fell on December 30, 2026.
The run opened at 20:29 UTC. By 20:39 the research reports included
the rotation, two types of noise example and a finite reversal.
At 20:48 the lead froze the first mathematical packets for review.
By 20:59 a second formalization cycle and two full manuscript readings
had been completed. The work
proceeded in parallel, so the sequence describes the development of
the arguments without assigning priority among agents.

\paragraph{The first calculation.}
At an orthogonal design, thresholding a null coordinate saves an
amount linear in a small positive threshold, while the corresponding
cost on a large signal is quadratic to leading order. The literature
search located the two-coordinate calculation in Fischer and
Heuer~\cite{FH}. The problem left by that calculation is that even
an error of order $n^{-2}$ in each risk can conceal the sign of the
step from one risk to the next.

\paragraph{Two ways to compare samples.}
The first round of agents found that averaging perturbations of the
Gram matrix could cancel their linear contribution. Another group
kept the translated absolute values in the exact face integrals,
which allows a coefficient to approach zero. For the direct argument
the decisive change was to rotate the rows after conditioning on the
error vector. In the usual coupling, the new observation changes the
normalized score on the scale $n^{-1/2}$. After rotation we can use
the same Gaussian vector for the two scores, changing only its
multiplier. This step led to the finite-variance argument. It
preserves the marginal experiments needed to compare expectations.

\paragraph{Where comparisons fail.}
The suggested alternating noise example could not by itself settle
the question for the prefixes of a single sequence. On checking the
ridge formalization, agents found that its model uses just such
prefixes. A further construction allocated variance to different
latent events in successive blocks. The change in the optimized
constant had to outweigh a doubling of the sample size. A separate
search for finite failures under the Gaussian model turned on the
difference between least squares at zero and the limit through
positive penalties when the design has a null space.

\paragraph{From asymptotics to a sufficient sample size.}
For the quantitative argument, the agents retained the actual Gram
matrix when increasing the signal. The derivative of prediction loss
then contains a quadratic form of uncertain sign. Integrating by parts
before conditioning on the selected support gives a positive term.
A change of score preserving the fit, together with two conditional
moments of a deleted design, controls what is lost in changing the
Gram matrix. This is the argument in Proposition~\ref{w11prop}.

\paragraph{A correction in the numerical work.}
An agent checking the tuning calculation found a missing inverse
power of the least Gram eigenvalue in the bound on the variation
due to fitting a penalty by simulation. The authoring agent
corrected the powers, reran the calculation, and a second pass
reproduced the corrected bounds. This affected the bound on
statistical error, leaving the grid calculation unchanged. The
simulations could not certify the sign of the oracle difference.

The draft readers also caught a scope error in the first abstract.
The error law there was described without specifying mean zero.
The proof uses convergence of the empirical second moment to the
variance, so this assumption was restored to match Theorem~\ref{main}.

\paragraph{Revising the paper.}
In a discussion after the first delivery, all six editorial readers
favored returning to a coefficient of order $n^{-1/2}$. This led to
Corollary~\ref{w03:crossover} and the simulation in
Table~\ref{tab:local}. Comparing the effect of signs at fixed signal
variance led to a second covariance example, where the ordering
reverses. The agents retained a scalar quadrature calculation because the
dense optimum can escape a numerical grid.

One editor asked whether estimating the covariance in the proposed
tuning rule might actually improve on the best deterministic penalty.
Two agents independently recalculated the second-order difference
in Section~\ref{plugin:second}. Another agent found the competing
effect of the preliminary test in Proposition~\ref{pilotfailure}.
The editors chose this example over a broader survey of penalties and moved
the detailed sample size calculation to Appendix~\ref{detailbound}.
The agents drafted all these additions and the accompanying figures.

In the subsequent reading, twelve writers and eight proofreaders
independently compared the illustrated draft with the two writing
samples. Several readers lost track of the two uses of an orthogonal
projection. In Section~\ref{w04:geometry} its trace counts selected
variables, whereas in Section~\ref{w05sec} we need the squared norm
of the projected error. The lead editor and writers reorganized the
exposition around the two-coefficient example to explain why these
quantities, in units with $\sigma^2=1$, can have different
expectations even at optimal tuning. In reading the revision,
the agents also caught two missing qualifications. Centering of
the Gaussian covariates is needed in the rotation argument, and
the proof of Proposition~\ref{w09flat} uses Gaussian errors in
evaluating two conditional tails. The abstract and the proposition
now specify the respective assumptions.

\paragraph{Review of earlier work.}
The subsequent literature review changed our account of what needed
proving. In particular, the agents identified the projected error in
Huang's calculation and both scalar dense approximations in Fischer
and Heuer. They reduced the proof of the selection identity to
a Gaussian distance derivative and a degrees of freedom calculation
at a shifted response. They retained the comparison on a common
probability space, where the change of units and the bound on errors
when supports disagree are essential. The accompanying citation
audit records these decisions.

\subsection{Guide to the Lean formalization}
In the accompanying Lean project, use the version specified in
\texttt{lean-toolchain}. The Mathlib revision starts with
\texttt{f897ebcf}. The project README gives the dependency and
cache instructions. Run \texttt{lake build} and then
\texttt{python3 audit.py} from that directory. The audit queries the
axioms of the named theorems. The build succeeded. The audit of 63
declarations in 13 modules reported only dependencies among
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The verification index records the
correspondence between files and results.

The Gaussian specialization in \texttt{Sampling.lean},
\texttt{lasso\_conditional}, takes a fixed population
and a measurable fitting rule as inputs. The population specifies the
Gaussian laws of linear combinations of training rows, errors and
the test point. The rule supplies an optimality certificate and the
minimum-norm tie convention. Constructing the rule from the data
and proving it measurable are outside this development.

The entry point in \texttt{Lasso/Comparison.lean} is
\texttt{expected\_oracle}. Write $Q_n(t)=nR_n(t\sqrt n)$.
The result assumes eventual integrability at every penalty and
eventual attainment of a global optimum in a common set $D$ of scaled
penalties. It assumes $F$ restricted to $D$ has a positive minimum at $t_*\in D$ and,
uniformly on $D$,
\[
  |Q_n(t)-F(t)|\le a_n,\qquad
  n|Q_n(t)-Q_{n+1}(t)|\le b_n,\qquad a_n,b_n\longrightarrow0 .
\]
From these hypotheses Lean derives the limit $F(t_*)$ of the
$n^2$-scaled oracle gain and strict improvement for all sufficiently
large integers $n$. In particular, the comparison requires no unique
finite-sample optimum. The hypotheses do considerable mathematical
work. The agents have supplied conventional proofs for the Lasso
estimates, without deriving those estimates in Lean. To see how the
second estimate follows for fixed signals, observe that $n(Q_n-Q_{n+1})$ is $n^2$ times the risk
difference at common $t$ minus $nQ_{n+1}/(n+1)$, and both terms
converge uniformly on compact intervals to $F$. The identification
of the limiting risk, the changes of support in the coupling, the
uniform expansion, and the counterexamples remain outside this
formal proof.

The second cycle added
\texttt{Localization.lean}. Its theorem \texttt{gain\_of\_event} derives
attainment on a compact interval from continuity, a positive continuous
profile, a bound on least squares risk and an event of probability
at least one half with the two error bounds of Section~\ref{prelim}.
It still assumes the uniform estimates. In applying this reduction one
must supply the event, derive the inequalities from the design, and
identify the expected squared norm with the integrated prediction loss.

\subsection{Supporting results}
The formalization includes standard scalar soft thresholding in
\texttt{M16.lean} and the implication from the optimality certificate
to minimization and uniqueness at full column rank in
\texttt{Design.lean}. The file \texttt{Gaussian.lean} treats the
scalar Gaussian second moment and a strict improvement for the
isotropic sparse risk profile. These are supporting calculations.
The comparison theorem assembles the optimization and limit arguments
for this project. The agents examined the Dusini--Patil companion,
including its inverse moment results. The accompanying project
imports no code from that development.

\subsection{Correspondence between formal and informal claims}
The agents checked two points where the meaning of the formal statement
could easily change. In \texttt{Comparison.lean}, the definition
\texttt{risk} integrates the loss at a fixed penalty, and
\texttt{optimal} takes the infimum of those integrals. The formal
penalty is a nonnegative real with an extra value for infinity.
Reparametrization by $\sqrt n$ covers this whole domain for $n>0$.

More subtly, the real-valued integral used here in Lean takes the
value zero for a nonintegrable function. This would be disastrous if
used to compare ordinary least squares with a finite-risk rule at
the interpolation threshold. The formal reduction assumes
integrability for every penalty once $n$ is large, and its
statistical interpretation is confined to that range. The
finite-sample reversal in the text uses an infinite expected loss at
zero penalty. The formal comparison provides no verification of that
example. Nor does it cover the scalar all-size result, the dense
penalty equivalent, the explicit sample bound, the weighted variant,
the noise constructions or the numerical experiments. This revision
adds no Lean declarations. The local-signal comparison, correlated
examples and all results for the rule chosen from the observations
are informal.

\clearpage
\section{Proof of the sufficient sample size bound}\label{detailbound}

We prove Proposition~\ref{w11prop}, using the whitened coordinates
of Section~\ref{prelim}. Recall that the two quantities in these
coordinates which depend on the sample size are the signal
$\sqrt n A\beta$ and the joint law of the normalized Gram matrix
and score. For Gaussian errors, conditionally on the Gram matrix the
law of the score is the same function of this matrix at every
sample size. This will allow us to treat the two changes separately.

\begin{proof}
We may take $\sigma=1$, dividing the response, coefficients and penalty
by $\sigma$ and the risks by $\sigma^2$. Write $m=n+1$,
$a=\sqrt{m/n}$ and $h=\sqrt n A\beta$. We will only need the comparison
at deterministic scaled penalties $t$ for which $Q_n(t)\le1.01d$.
Indeed, these include a sequence approaching the infimum since
$Q_n(0)=nd/(n-d-1)<1.01d$, and they are all finite since the zero
fit costs at least $9d$.

Fix such a $t$ and write $W_k$ for the normalized whitened Gram
matrix from $k$ rows. For positive definite $W$ and $1\le b\le a$, let
\[
 x=W^{1/2}g,\qquad w_b=v(W,x,bh,t),\qquad
 J_b(W)=\E_g|w_b|^2,
\]
where $g$ is standard Gaussian independent of the design. In particular
$Q_n(t)=\E J_1(W_n)$ and $Q_m(t)=\E J_a(W_m)$, since the same
coefficient vector $\beta$ gives the signal $ah$ at sample size $m$.
Thus, adding and subtracting $n\E J_a(W_n)$, we find that the gain
at this $t$, multiplied by $nm$, is
\begin{equation}\label{w11split}
 m\E[J_1(W_n)-a^{-2}J_a(W_n)]
   +n\E[J_a(W_n)-J_a(W_m)] .
\end{equation}
The factor $a^{-2}$ puts the two losses in the first term in the same
units. We will show that this term is bounded below by a positive
constant, up to an error of order $d^3/n$, and that any loss in
the second term is itself at most of order $d^3/n$.

\medskip
\noindent\emph{Bounds from the risk at the chosen penalty.}
Recall that the bound on $|v|$ in Section~\ref{prelim} involved
$t\sqrt d\,\|A^{-1}\|$. To obtain a sample size bound independent of
the conditioning of $\Sigma$, we will instead use the assumption
on $Q_n(t)$ to control how far the penalty moves the fit when the
score is zero.

Call $W$ good if $\|W-I\|\le1/4$, an event denoted by $G$.
For $W=W_k$, $k=n,m$, we have
\[
 \Pp(G^c)\le p=2\cdot9^d e^{-n/512},\qquad
 \E\|W-I\|^2\le d(d+1)/k .
\]
For the first bound, a maximal $1/4$-separated set on the sphere has
at most $9^d$ points by packing balls of radius $1/8$. It detects at
least half the operator norm in absolute quadratic form by the triangle
inequality. On each net direction use
$\Pp(|\chi_k^2/k-1|>r)\le 2e^{-kr^2/8}$ for $0<r<1$, from the
chi-square moment generating function. The second bound follows by
summing entry variances.

Put $w_b^0=v(I,0,bh,t)$. The optimality condition
$x-Ww_b\in t\partial f(bh+w_b)$ shows that $w_b$ is also the
error at Gram matrix $I$ and score $x+(I-W)w_b$. At the identity
the fit is a nonexpansive function of the score, so
$|w_1^0|\le 1.25|w_1|+|x|$ on $G$. Taking $L^2$ norms
with the indicator of $G$ at $W_n$ and using $\E|x|^2=d$ gives
\[
 |w_b^0|\le b|w_1^0|
 \le a(1.25\sqrt{1.01}+1)\sqrt{d/(1-p)}\le 2.5\sqrt d .
\]
Indeed $w_b^0/b$ uses shift $h$ and penalty $t/b$. Comparing
the two objective minima shows that reducing the penalty cannot
increase the squared distance to the unpenalized fit.

It will be convenient to make the quadratic part of the objective
Euclidean, at the expense of changing the norm in which we measure
prediction error. Write
\[
 U=W^{1/2}w_b,\qquad H=bW^{1/2}h,\qquad V=H+U .
\]
Completing the square, we have
$V=\prox_{t f(W^{-1/2}\,\cdot)}(H+g)$, where $\prox_{g_0}(y)$
denotes the minimizer of $|v-y|^2/2+g_0(v)$. Thus $V$ is the fit,
$U$ its error, and $g-U$ the residual in this problem.
At $g=0$ on $G$ we have
$|w_b|\le |w_b^0|+|w_b|/4$ by the same score comparison.
Both the proximal map and its residual are nonexpansive by subgradient
monotonicity. Consequently
\begin{equation}\label{w11good}
 \max(|U|,|g-U|)\le |g|+4\sqrt d\qquad\text{on }G .
\end{equation}

We also need to control the cost of discarding $G^c$. For arbitrary
$W$ put $\kappa=\|W^{-1}\|$. At zero score the difference
$e=v(W,0,bh,t)-w_b^0$ satisfies
$e^\top W e\le e^\top(I-W)w_b^0$ by subtracting the two optimality
conditions and using monotonicity of the subgradient. Bounding $|e|$
and then varying $g$ by nonexpansiveness in the new coordinates gives
\[
 |w_b|\le (1+\kappa\|I-W\|)|w_b^0|+\sqrt\kappa |g|.
\]
The $L^8$ norms of $\kappa$ and $\|I-W\|$ are at most $2d$ and $3d$
by bounding with traces. Indeed the eight denominators in
Section~\ref{prelim} satisfy $k-d+1-2j\ge k/2$, and
$\tr W\sim\chi^2_{kd}/k$.
Thus by H\"older's inequality,
\[
 \|\,|w_b|\,\|_{L^4}
 \le (1+6d^2)2.5\sqrt d+\sqrt{2d}\,3^{1/4}\sqrt d\le20d^{5/2}.
\]
Discarding any one risk on $G^c$ therefore costs at most
$400 d^5\sqrt p$ in expectation.

\medskip
\noindent\emph{Increasing the signal.}
We now consider the first term of \eqref{w11split}, so $W=W_n$.
Let $P$ project orthogonally onto the span of the active columns of
$W^{1/2}A$, i.e., those with nonzero coefficients when $V$ is
expressed in this basis. On a cell with fixed support and signs, the
normal equations give $D_gV=P$ and $PV=V$. Since $V$ depends on
$H,g$ only through $H+g$, on the same cell we have
\[
 b\partial_b U=(P-I)H=(I-P)U .
\]
The exceptional boundaries have Gaussian measure zero at each $b$
by full rank. The paths are continuous piecewise affine, so Fubini
allows us to integrate in $b$ almost surely. In particular,
$b\partial_b|U|^2=2|(I-P)U|^2\le2|U|^2$, so $|U(b)|\le b|U(1)|$.
For the actual prediction loss, recall that $|w_b|^2=U^\top W^{-1}U$.
Differentiating gives
\[
 -\partial_b (b^{-2}|w_b|^2)=2b^{-3}U^\top W^{-1}PU .
\]
If $W=I$, the quadratic form on the right is simply $|PU|^2$,
the contribution from the selected subspace that we encountered
in Section~\ref{w05sec}. In general $W^{-1}$ and $P$ need not
commute. The quadratic form can even be negative. On $G$, however,
$\|W^{-1}-I\|\le(4/3)\|W-I\|$, whence
\[
 U^\top W^{-1}PU\ge |PU|^2-\tfrac43\|W-I\||U||PU|
 \ge |PU|^2/2-\|W-I\|^2|U|^2 .
\]
Keeping the square on the last matrix norm will give us an error
of order $1/n$ after averaging for fixed $d$.

It remains to explain why we can lower bound the mean square of
$PU$. On $G$ we can bound the mean square of $V-H$ in terms of
the risk at $b=1$, which is small compared with the squared signal
length.
We would like to take advantage of this fact in an integration by
parts in the direction of $H$. The difficulty is that the projection
$P$ can jump as we vary $g$. But $V$ belongs to its range, so that
\[
 V^\top PU=V^\top U,\qquad \nabla_g(V^\top U)=V+PU
 \quad\text{almost everywhere}.
\]
Since $V^\top U$ is continuous across the cells, we can integrate
its derivative by parts. This will let us bound a component of the
fit in terms of the mean square of $PU$.

Write $s_b^2=\E[\mathbf1_G|PU|^2]$ and $e=H/|H|$.
Gaussian integration by parts conditional on $W$, then Cauchy--Schwarz,
give
\begin{align*}
 \E[\mathbf1_G e^\top(V+PU)]
 &=\E[\mathbf1_G(e^\top g)V^\top PU]
 \le s_b\sqrt{1.25b^2|h|^2+d+2}.
\end{align*}
Indeed $|V|\le |H+g|$ and
$\E_g[(e^\top g)^2|H+g|^2]=|H|^2+d+2$.
Continuity cancels all interior endpoint terms in one-dimensional
integration by parts, and growth is at most quadratic.
On the other hand, substituting $V=H+U$ on the left and using
$|U(b)|\le b|U(1)|$ and $\E[\mathbf1_G|U(1)|^2]\le1.25 Q_n(t)$,
we lower bound the left side by
\[
 (1-p)\sqrt{0.75}\,b|h|-b\sqrt{1.25\cdot1.01d}-s_b .
\]
In particular, dividing by $b|h|\ge3\sqrt d$ and using $p\le0.01$ gives
\[
 s_b\ge
 \frac{0.99\sqrt{0.75}-\sqrt{1.25\cdot1.01}/3}
 {\sqrt{1.25+1/3}+1/3}\ge1/4.
\]
Since $\E_g|U|^2\le25d$ on $G$ by \eqref{w11good}, integration
against $2m b^{-3}\,db$, a probability measure on $[1,a]$, bounds
the first term of \eqref{w11split} below by
\[
 1/32-50d^3/n-400m d^5\sqrt p .
\]

\medskip
\noindent\emph{Deleting one row.}
We next compare the two Gram matrices at $b=a$. Let $W=W_m$
and let $W'=W_n$ be obtained by omitting the last row and normalizing
by $n$. The second term of \eqref{w11split} has a factor of $n$ in
front of it. Thus even for fixed $d$ a bound of order $1/n$ on the
change in expected conditional risk could cost us all of the gain
we just obtained. We will use that, relative to the full Gram matrix,
the smaller Gram matrix is conditionally unbiased and even its
inverse has bias of order $1/n^2$ for fixed $d$.

More precisely, let $B=W^{-1/2}W'W^{-1/2}$. Then
\begin{equation}\label{w11delete}
 \E[B\mid W]=I,\qquad \E[B^{-1}\mid W]=(1+c)I,
 \qquad c=\frac{d+1}{m(n-d-1)} .
\end{equation}
Indeed $B=(m/n)(I-zz^\top)$, where $z^\top$ is the last row of
$XA^{-1}W^{-1/2}/\sqrt m$ for the larger design. Its columns are
orthonormal. Left multiplication by an independent uniform
orthogonal matrix preserves the joint law with $W$. Thus conditionally
on $W$, $z$ has the law of the first $d$ coordinates of a uniform
unit vector in $\R^m$. In particular $\E|z|^2=d/m$ and
$|z|^2/(1-|z|^2)$ is a ratio of independent chi-squares with
$d,m-d$ degrees of freedom, of mean $d/(m-d-2)$. Using rotational
invariance in $\R^d$ and
\[
 B^{-1}=\frac nm\left(I+\frac{zz^\top}{1-|z|^2}\right)
\]
gives \eqref{w11delete}.

How do we arrange for only these two moments to enter the comparison?
If we used the same $g$ at both designs, the error at $W'$ would
depend on which coordinates enter or leave the fit on deleting a
row. Instead, in the integral defining $J_a(W')$ we make the
change of variables
\[
 x'=x+(W'-W)w_a .
\]
Indeed $x'-W'w_a=x-Ww_a$, so by the optimality condition the error
at $W',x'$ is exactly $w_a$. Interchanging the matrices gives the
inverse map. We must account for the change in Gaussian density
as well as the Jacobian. For positive $t$ this is Zhou's comparison
of two designs at a fixed augmented estimate~\cite[eq.~(7.1)]{Zhou}.
We work in score coordinates to include $t=0$ and to average over
the deleted row.

On each cell the Jacobian is $\det(I+(B-I)P)$ since
$D_xw_a=W^{-1/2}PW^{-1/2}$. In an orthonormal basis adapted
to the range and kernel of $P$, the matrix inside the determinant
is block lower triangular with identity on the second diagonal
block. Thus the Jacobian is the determinant of the compression
$B_P$ of $B$ to the range of $P$, with empty determinant one.
Consequently $J_a(W')=\E_g[|w_a|^2\exp(\ell)]$, where, writing
$r=g-U$ and expanding the Gaussian densities using
$W^{-1/2}x'=BU+r$,
\[
 \ell=\log\det B_P-\tfrac12\log\det B
 -\tfrac12\big[ U^\top(B-I)U+r^\top(B^{-1}-I)r\big].
\]
The two quadratic terms already have the desired form, since $U,r$
are fixed given $W,g$. For the determinants it suffices to have a
one-sided estimate. We have $\log\det B\le\tr(B-I)$ and
\[
 \log\det B_P\ge\tr(I_P-(B_P)^{-1})\ge-\tr(P(B^{-1}-I)),
\]
where $I_P$ is the identity on the range of $P$. The first inequality
uses $\log y\ge1-1/y$ and the second uses
$(B_P)^{-1}\preceq (B^{-1})_P$ by the Schur complement.
Using $\exp(\ell)\ge1+\ell$ and \eqref{w11delete} at fixed $W,g$
now yields
\[
 \E[J_a(W')\mid W]-J_a(W)
 \ge -c\,\E_g[|w_a|^2(d+|r|^2/2)] .
\]
Here the contribution from $B-I$ vanishes, and we used $\tr P\le d$.
On $G$ the last expectation is at most $600d^2$ by \eqref{w11good},
since $\|\,|g|\,\|_{L^4}\le3^{1/4}\sqrt d$ and
$|w_a|^2\le4|U|^2/3$. On $G^c$ we may simply discard the nonnegative
$J_a(W')$ and apply our earlier bound to $J_a(W)$.

Thus \eqref{w11split} is at least
\[
 1/32-50d^3/n-600nc d^2-800m d^5\sqrt p\ \ge\ 1/64 .
\]
Here $nc\le2.01d/n$ and $800m d^5\sqrt p<10^{-3}$, the latter
by substituting $d^3\le n/10^5$, $d\le n/10^5$ and using the
decrease of $(n+1)n^{5/3}e^{-n/1100}$ for $n\ge10^5$.
Finally, the larger sample's oracle risk is at most its risk at
the scaled penalty $t$ used in this comparison. Taking a minimizing
sequence at size $n$ and restoring the factor of $\sigma^2$ gives
the claimed lower bound.
\end{proof}

\end{document}